\pdfoutput=1
\documentclass{article}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage[english]{babel}
\usepackage[hyperfootnotes=false]{hyperref}

\usepackage[preprint]{icml2027}
\hypersetup{pdftitle={VC Dimension Controls Stable Sample Compression},pdfauthor={Hazar Yueksel},pdfsubject={},
  pdfkeywords={statistical learning theory, stable sample compression, VC dimension, formal verification}}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{positioning}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{mainthm}{Main Theorem}
\newtheorem*{timethm}{Running Time Theorem}
\newtheorem*{declemma}{Decoder Lemma}
\newtheorem*{indclaim}{Induction Claim at Level $\ell\ge1$}
\newcommand{\N}{\mathbb N}

\newcommand{\Hc}{\mathcal H}
\newcommand{\Fc}{\mathcal F}
\newcommand{\vc}{\operatorname{VC}}
\newcommand{\id}[1]{\texttt{\small\detokenize{#1}}}
\icmltitlerunning{VC Dimension Controls Stable Sample Compression}
\newenvironment{conditions}{\begin{list}{}{\setlength{\topsep}{3pt}\setlength{\partopsep}{0pt}\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}\setlength{\leftmargin}{22pt}\setlength{\labelwidth}{17pt}\setlength{\labelsep}{5pt}}}{\end{list}}
\begin{document}
\renewcommand{\today}{January 2027}
\twocolumn[
  \icmltitle{VC Dimension Controls Stable Sample Compression}
  \begin{icmlauthorlist}
    \icmlauthor{Hazar Yueksel}{}
  \end{icmlauthorlist}
  \icmlkeywords{Statistical learning theory, stable sample compression, VC dimension, formal verification}
  \vskip 0.3in
]
\makeatletter\global\icml@noticeprintedtrue\makeatother
{\let\thefootnote\relax\footnotetext{\hspace*{-1.8em}Correspondence to: Hazar Yueksel, \href{mailto:hazar@hazaryueksel.com}{hazar@hazaryueksel.com}. \textit{Preprint. \today.}}}
\begin{abstract}
A sample compression scheme keeps a few examples of a realizable
sample, which determine a predictor that fits it. It is
stable if deleting discarded examples changes neither the retained set
nor the predictor. We prove that every binary class of VC dimension $d$
has, on any domain, a stable scheme of size $f(d)$ without auxiliary bits. Its predictor may
have to lie outside the class. The theorem
answers a question of Wu, whose lower bound rules out polynomial $f$. Concurrent work of Hanneke and Shaeiri
also answers it, with a doubly exponential $f$. Our $f$ is
triply exponential, but $62$ examples suffice for $d=2$. The theorem also gives a
learner that fits all realizable data and allows exact unlearning: a stored core of size depending only
on $d$ and $r$ yields the retrained model after any $r$
deletions. If the corresponding dimension is finite, stable schemes
follow for multiclass learning, exact regression, robust classification and credit
attribution, the last answering a question of Livni et al.\ on countable domains.
The proof splits the class by the first mistake on few examples, which a regularized game
selects stably. All theorems, lemmas and propositions of this paper except a bound on the running
time are verified in Lean 4.
\end{abstract}

\section{Introduction}

Train a model, delete some of the training examples and train again. Which
examples can make a difference? \emph{Exact unlearning} asks for the very model
that retraining on the remaining data would give \citep{caoyang,ghazi}. If only few examples matter, a system need not
keep all its data to honor deletion requests. Take a threshold on a line
(Figure~\ref{fig:line}). Keep the leftmost positive example and
predict positive from that point onwards. If no example is positive, keep nothing
and predict zero everywhere. On realizable data, that is, data labeled by some
threshold, this fits every example. Now delete any examples that were not kept and
run the rule again. It keeps the same example and makes the same predictions everywhere.
The trained model already is the retrained one. If the kept example is deleted, the next
positive one takes its place. So the $r+1$ leftmost positive examples suffice for any $r$
deletions.

We prove that finite VC dimension suffices for such a learner. The VC dimension
of a class of binary functions is the largest number of points that it can label
in every possible way. For every class of VC dimension $d$ we construct a learner that fits all
realizable data and depends, in this strong sense, on at most $f(d)$ examples,
however many there are. For $d=2$ our bound is $62$, but our method is slow. For a finite class it goes through
all subsets of at most $13$ examples. For $d\ge3$ the bound itself is impractical.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.325cm,y=0.5cm,font=\footnotesize]
\foreach \y/\cut in {0/9,-1/9,-2/11}{\draw[gray] (0,\y)--(18,\y);\draw[very thick] (\cut,\y)--(18,\y);}
\foreach \x in {1,3,4,7}{\draw[fill=white] (\x,0) circle (2.1pt);}
\foreach \x in {9,11,12,15,17}{\fill (\x,0) circle (2.1pt);}
\foreach \x in {3,7}{\draw[fill=white] (\x,-1) circle (2.1pt);}
\foreach \x in {9,11,17}{\fill (\x,-1) circle (2.1pt);}
\foreach \x in {1,3,4,7}{\draw[fill=white] (\x,-2) circle (2.1pt);}
\foreach \x in {11,12,15,17}{\fill (\x,-2) circle (2.1pt);}
\foreach \x/\y in {9/0,9/-1,11/-2}{\draw (\x,\y) circle (4.2pt);}
\node[right] at (18.2,0) {all data};
\node[right] at (18.2,-1) {4 deleted};
\node[right] at (18.2,-2) {kept one deleted};
\end{tikzpicture}
\caption{A rule that depends on one example. Filled points are positive, the ringed
one is kept, and the rule predicts one on the thick line.}
\label{fig:line}
\end{figure}

This is a \emph{sample compression scheme} \citep{lw,fw}. An encoder
keeps a few examples, and a decoder turns them into a predictor
that fits the sample. The scheme is \emph{stable} if deleting
discarded examples never changes the retained set, and hence never the predictor.
This helps generalization. In a leave-one-out test on a realizable sample, omitting a discarded
example leaves the predictor unchanged, so it still classifies that example correctly. Only
retained examples can cause mistakes. For $n$ i.i.d.\ realizable examples on a finite
domain, a stable scheme of size $k$ has risk $O((k+\log(1/\delta))/n)$ with confidence $1-\delta$, without a $\log n$
penalty \citep{bousquet,hk}.

\begin{mainthm}\label{thm:main}
There is a function $f:\N\to\N$ such that for every $d$, every
domain $X$ and every $\Hc\subseteq\{0,1\}^X$ with $\vc(\Hc)\le d$
there are an encoder $\kappa$ and a decoder $\rho$ with the following
property. For every finite sample $S$ that $\Hc$ realizes,
\[
\begin{gathered}
 \kappa(S)\subseteq S,\quad |\kappa(S)|\le f(d),\quad
 \rho(\kappa(S))\text{ fits }S,\\
 \kappa(S)\subseteq U\subseteq S\ \Longrightarrow\ \kappa(U)=\kappa(S).
\end{gathered}
\]
\end{mainthm}

There is no side information. The last line is stability as in \citet[Definition~14]{bousquet} and preference in \citet{cg}.

How large must the retained set be? For ordinary compression, counting examples and auxiliary
bits, the exponential bound of \citet{moran} has been improved to $O(d^2\log^2 d)$ \citep{cai}
and, in recent manuscripts, to $O(d^2)$ \citep{huanglu,yhuang,li}. For stable compression,
quadratic lower bounds \citep{benevides,hs} were followed by an exponential one. \citet{wu} gave
finite classes of VC dimension $d$ that need $\Omega(2^{d/2}/d^{1/4})$ retained examples even with
unlimited side information. Could the cost be unbounded at a \emph{fixed} VC dimension
\citep[p.~15]{wu}? The Main Theorem says no, and so does concurrent work of \citet{hsstable}, also with fixed
retained sets. Wu's question and the lower bounds concern a weaker
notion \citep[Definition~8]{hk}. There deleting discarded examples may change the retained set,
but not the predictor. So we prove more than was asked, and the lower bounds still hold.

The same $f$ works for finite and infinite classes. Our
recurrence \eqref{eq:cost} gives $f(0)=0$,
$f(1)\approx4.4\cdot10^{10}$, $\log_2f(2)\approx1.1\cdot10^{38}$ and
$\log_2\log_2 f(d)=\Theta(2^d)$ for $d\ge2$. So $f$ is triply
exponential, and the theorem is qualitative. But one example
suffices at $d=1$ \citep{bendavid,zrl}, and $62$ suffice at
$d=2$ (Theorem~\ref{thm:two}).

The Main Theorem also gives a characterization. A class has finite VC dimension if and only if some
deterministic learner fits all realizable samples and, for every $r$, can be retrained exactly after any $r$
deletions from nothing but a stored subset of at most $M_r$ examples, where $M_r$ does not depend on the sample. For our learner a stored \emph{core} of
at most $f(d)(f(d)+1)^r$ examples yields the retrained model after any $r$ deletions from
realizable data (Proposition~\ref{prop:delete}).
Stable schemes also follow for multiclass learning, regression, robustness and credit attribution
if the graph dimension, the pseudo-dimension or, in the last two cases, the VC dimension is finite
(Theorem~\ref{thm:cons}).

Stable schemes with predictors in $\Hc$ have no bound in $d$ alone \citep[Theorem~11 and
Remark~18]{bousquet}, not even at $d=1$ (Appendix~\ref{app:cons}). Without
stability, size $2^{O(d)}$ suffices for such predictors \citep{chernikov}.

\paragraph{How the rule predicts.}
The proof is an induction on the VC dimension. We call the points of $X$ \emph{locations}.
From a sample $S$ the rule first builds a
short ordered list of examples of $S$, the \emph{prefix}. A bounded
number of retained examples \emph{certify} this choice, that is, it stays the same if any others are
deleted. Samples with the same
prefix form a group. If all samples of the group that contain a location
give it the same label, the rule predicts this label there. If no sample
of the group contains the location, it predicts zero. These predictions
are final. At the other locations both labels occur in the group. We call them
\emph{variable}, and only they are passed to the next step. At the end none is left.

Table~\ref{tab:first} shows one step for the seven thresholds on
$\{1,\ldots,6\}$. Suppose that the group consists of all realizable
samples containing the prefix $(2,0),(5,1)$. They label $1,2$ by zero
and $5,6$ by one wherever they contain these points, so these
predictions are final. Only $3$ and $4$ are variable. Split the
thresholds by their \emph{first error}, the first prefix example that they mislabel. Each of the two error classes is constant on
$\{3,4\}$, so the dimension drops to zero there. The three thresholds without an error on the prefix are
dropped, since the next step does not need the true threshold.

\begin{table}[tb]
\caption{First errors of the thresholds on $\{1,\ldots,6\}$ on the
ordered examples $(2,0),(5,1)$. Each string records a threshold's
predictions at $1,\ldots,6$. Both error classes retain dimension one,
but neither shatters $\{3\}$ or $\{4\}$. The rule need not choose this prefix.}
\label{tab:first}
\centering
\small\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}llcl@{}}
\toprule
First error & Hypotheses & On $\{3,4\}$ & Shattered\\
\midrule
$(2,0)$ & $011111,\ 111111$ & $11$ & $\{1\}$\\
$(5,1)$ & $000000,\ 000001$ & $00$ & $\{6\}$\\
None & $000011,\ 000111,\ 001111$ & $00,01,11$ & $\{3\},\{4\}$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The obstacle.}
On the whole domain an error class can retain the full dimension, as in
Table~\ref{tab:first}. We can only say that, for a class of VC
dimension at most $d$, at most one error class shatters any \emph{fixed}
$d$-point set. If two did, consider the earlier of the two errors, at
the example $(x,y)$. All hypotheses in the first of the two classes
predict $1-y$ at $x$, so $x$ lies outside the set. All hypotheses in the
second predict $y$ at $x$. Together they would shatter $d+1$ points.

There is also a price. A class \emph{fits} a sample if one of its hypotheses does. An error class
may fail to fit small samples of the group. In Table~\ref{tab:first} only the first error class fits $(3,1)$, and
only the second $(3,0)$. So one class is not enough.

\paragraph{From one class to many.}
We replace a single class by a list of classes and continue with all
error classes of all classes in the list. A \emph{test} is a small labeled
subsample. We keep two conditions. Most classes fit each test, and few classes
shatter each set of a given size. The exceptional classes may vary with
the test or the set. One step lowers the size of the sets in the second
condition by one. The first condition must hold again for the error classes.

We build the prefix in rounds to make many error classes fit each test. A round extends the prefix $P$ by a few tests to a
prefix $Q$. This eliminates the hypotheses that do not fit $Q$. For every test $T$ in the sample, the added tests together eliminate at
least as many hypotheses as $T$ would, in a fixed fraction of the classes, which may depend on $T$. So in such a class at least as many
hypotheses fit $P$ and $T$ as fit $Q$.

Let $T$ contain an example $(x,y)$ at a variable location $x$. Then, in at least half of these classes, the round gives a new error
class that fits $T$, by an \emph{exchange} as in recursive teaching \citep{cct,hu}. Some sample of the
group contains $Q$ and the opposite example $(x,1-y)$. With few exceptions, each class has some hypothesis that fits
both $Q$ and $(x,1-y)$. This hypothesis fits $Q$ but not $T$. Since at least as many hypotheses fit $P$ and $T$ as fit $Q$, some
hypothesis of the class fits $P$ and $T$ but not $Q$. Its first error is an example added in this round, and its error class
fits $T$. So different rounds give different error classes that fit $T$.

No single test is
good enough for all classes, so we choose several by solving a zero-sum
game between tests. Their number does not depend on the length of the list, but the
number of examples that certify the choice can grow with it.

\paragraph{Related work.}
Stable schemes of size $O(d)$ are known for halfspaces, maximum classes
and intersection-closed classes \citep[Section~5]{bousquet}. For
finite Littlestone dimension $\mathrm{Ldim}$, \citet{zrl} obtain size $d$ if
$d\le1$ and $O(\min\{\mathrm{Ldim},d\log^2(2+\mathrm{Ldim}/d)\})$ if $d\ge2$, also with fixed
retained sets. If $\Hc$ is finite, then $\mathrm{Ldim}\le\log_2|\Hc|$. This gives the bound
$O(d\log^2(2+\log|\Hc|/d))$ of \citet{huanglusep}. These sizes are far smaller than $f(d)$
unless $\mathrm{Ldim}$ is astronomical. At $d=2$ a scheme of \citet{zrl} has size at most $\mathrm{Ldim}$, so less than
$62$ if $|\Hc|<2^{62}$. But $d$ does not control $\mathrm{Ldim}$. If all samples label a whole
finite domain, recursive teaching gives stable schemes of size $O(d^2)$
\citep{hu}. The difficulty is to serve all partial samples by one rule. At $d=1$ one example suffices. For every $d$ a
\emph{randomized} stable scheme, which may fail, has size $O(d\log n)$ on $n$ examples (Appendix~\ref{app:further}). The Main
Theorem goes further for $d\ge2$.

\paragraph{Concurrent work.}
\citet{hsstable} also prove the Main Theorem and answer the question of Wu. Their manuscript is dated December 2026 and was
posted on January 1, 2027. We found our proof independently and had verified it in Lean on December 27, 2026.
Their size $2^{O(d2^d)}$ for $d\ge1$ is doubly exponential in $d$, while our $f$ is triply exponential. If the dual VC
dimension is $O(d)$, they even obtain $2^{O(d^2\log(2d))}$. Both proofs use a regularized game to make a selection that
is stable under deletions. The main arguments differ. Ours is an induction on the VC dimension, and theirs refines a partition of
the class in rounds, each of which increases an entropy. Their size can replace $f(d)$ in Proposition~\ref{prop:delete},
in Theorem~\ref{thm:cons}(a)--(c) and, for realizable sequences, in Theorem~\ref{thm:cons}(d) (Appendix~\ref{app:cons}). New here
beyond their manuscript are the size $62$ for $d=2$, the stored core for exact unlearning, the four consequences in
Theorem~\ref{thm:cons}, the rule for data that are not realizable and the Lean proofs.

\section{What the Induction Must Preserve}\label{sec:model}
\subsection{Samples and Rules}

Logarithms are to base two.
Let $S\subseteq X\times\{0,1\}$ be finite. We call its elements $(x,y)$
examples or observations, and $x$ their location. A predictor $g:X\to\{0,1\}$
\emph{fits} $S$ if $g(x)=y$ for all $(x,y)\in S$. The sample is
realizable if some $h\in\Hc$ fits it. A finite set is shattered by
$\Hc$ if every binary labeling on it occurs in $\Hc$. We use
$\vc(\Hc)\le d$ to mean that all such sets have size at most $d$
\citep{vc}.

A \emph{rule} $(\kappa,g)$ assigns to every finite
$S\subseteq X\times\{0,1\}$ a \emph{retained set} $\kappa(S)\subseteq S$
and a predictor $g_S$ on $X$. Let $\Fc$ be a family of samples. The rule
\emph{serves} $\Fc$ at budget $k$ if for every $S\in\Fc$ the predictor
$g_S$ fits $S$, $|\kappa(S)|\le k$, and
\begin{equation}\label{eq:rule}
 \kappa(S)\subseteq U\subseteq S\ \Longrightarrow\
 \kappa(U)=\kappa(S)\text{ and }g_U=g_S .
\end{equation}
This must hold for \emph{all} such sets $U$, even outside $\Fc$.

The Main Theorem asks for a rule that serves all realizable samples. The
encoder sends $\kappa(S)$, and the decoder runs the rule on the set that it
receives, $\rho(K)=g_K$. By \eqref{eq:rule} with $U=\kappa(S)$ this gives
$g_S$. Conversely $\kappa$ and $\rho$ as in the Main Theorem give the rule
$g_S=\rho(\kappa(S))$. Sequences with repetitions are treated in Appendix~\ref{app:credit}.

\subsection{An Induction on Lists of Classes}

A \emph{test} is a small labeled
sample $T$. A class \emph{fits} $T$ if one of its functions fits $T$. Different
classes may fit different tests. Put
$\varepsilon=1/8192$. Until Section~\ref{sec:passage} the domain is finite.

\begin{indclaim}
There are integers $s\ge1$ and $q\ge2$ and a function $c:\N\to\N$ that
depend only on $\ell$ and have the following property. Let $X$ be any
finite domain, $\Fc$ any family of samples on $X$, and $V_i$, $i\in I$,
any list of $m=|I|\ge1$ classes of binary functions on $X$, with
repetitions allowed. Assume that
\begin{conditions}
\item[\textup{(F)}] for each $S\in\Fc$ and each test $T\subseteq S$ with
$1\le|T|\le s$, at most $\varepsilon m$ classes fail to fit $T$, and
\item[\textup{(D)}] for each $\ell$-point set $D\subseteq X$, at most $m/q$
classes shatter $D$.
\end{conditions}
Then some rule serves $\Fc$ at budget $c(m)$.
\end{indclaim}

Here $s$ and $q$ must not depend
on $m$, because the next step creates many new classes.
None of $s$, $q$ and $c(m)$ depends on $X$, so one $f$ serves all
domains. At level $\ell$ we write $c_\ell$.

A class of VC dimension at most $d$ enters at level $d+1$. Use a list
with one entry, the class itself, and take $\Fc$ to consist of all
realizable samples. The class fits every test and shatters no
$(d+1)$-point set. The rule then costs $f(d)=c_{d+1}(1)$. This also covers $d=0$
and the empty class.

\paragraph{Variable locations.}
Call a location \emph{variable} in a family if both labels occur
there among samples of that family. The \emph{variable part} of a sample
is its restriction to variable locations. On the other locations predict the
unique observed label, or zero if there is none. It suffices to serve the
variable parts. Applying such a rule to the variable part of each sample
costs the same, since restriction preserves inclusion.

\paragraph{Base case.} Level $1$ serves VC dimension zero. Take $s=1$,
$q=2$ and $c(m)=0$. If a
location $x$ is variable, each class misses one of the two tests
$\{(x,0)\}$, $\{(x,1)\}$ or shatters $\{x\}$. The three exceptional sets
together have size at most $2\varepsilon m+m/2<m$, a contradiction. So no location is variable. Retain nothing and use the
fixed predictions.

\paragraph{Grouping by a certified choice.}
Let $A$ and $\gamma$ be functions of finite sets, with
$A(S)\subseteq S$. We say that $A$ \emph{certifies} $\gamma$ at $S$ if
$A(S)\subseteq U\subseteq S$ implies $A(U)=A(S)$ and
$\gamma(U)=\gamma(S)$. In this language \eqref{eq:rule} says that $\kappa$
certifies $g$. Suppose that at every $S\in\Fc$ the map $A$ certifies
$\gamma$ and $|A(S)|\le k_0$. For each value $v$ let a rule
$(\kappa^v,g^v)$ serve the group $\{S\in\Fc:\gamma(S)=v\}$ at budget $k$.
At $S$ find $v=\gamma(S)$, retain $\kappa(S)=A(S)\cup\kappa^v(S)$ and
predict $g_S=g^v_S$. This rule serves $\Fc$ at budget $k_0+k$.

To see why, let $S\in\Fc$, $v=\gamma(S)$ and
$\kappa(S)\subseteq U\subseteq S$. Since $A(S)\subseteq U$, we have
$A(U)=A(S)$ and $\gamma(U)=v$, so $U$ is sent to the same rule. Since
$\kappa^v(S)\subseteq U$ and $S$ lies in the group of $v$, also
$\kappa^v(U)=\kappa^v(S)$ and $g^v_U=g^v_S$. Together this is
\eqref{eq:rule}. The argument needs the rule of the group on
intermediate sets outside $\Fc$. All our rules are therefore defined on
every finite labeled set. In a group without samples of $\Fc$ they retain
nothing and predict zero. All orders and choices are fixed before
any sample is given.

\subsection{Plan of the Induction Step}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\footnotesize,>=stealth,
 st/.style={draw,rounded corners=1.5pt,align=center,text width=7.4cm,inner sep=3pt},
 ar/.style={->,semithick}, lb/.style={right=2pt}]
\node[st] (a) {\textbf{$m$ parents} $V_i$ at level $\ell+1$\\
 few shatter a given $(\ell+1)$-set, few miss a given test};
\node[st,below=0.42cm of a] (b) {\textbf{at most $ma$ children} $V_{i,z}$, one for each
 parent $i$\\ and each prefix element $z$\\ at most $2m$ shatter a given $\ell$-set,\\
 at least $2qm$ fit a given test};
\node[st,below=0.42cm of b] (c) {\textbf{$j$ survivors}, where $2qm\le j\le ma$\\
 at most $j/q$ shatter a given $\ell$-set,\\ at most $\varepsilon j$ miss a given test};
\node[st,below=0.42cm of c] (d) {\textbf{level $\ell$} serves the variable parts};
\draw[ar] (a)--(b) node[midway,lb] {prefix $C$, first errors};
\draw[ar] (b)--(c) node[midway,lb] {screening with a set $T^*$};
\draw[ar] (c)--(d) node[midway,lb] {induction claim};
\end{tikzpicture}
\caption{One induction step if some variable part is not empty. A class misses a test if none of its
functions fits it. The given tests have size at most $s'$ for the parents, $p$ for the children and $s$ for the
survivors, and for the last two they lie in variable parts. Retained examples certify both groupings. All parameters are in Table~\ref{tab:param}.}
\label{fig:step}
\end{figure}

Figure~\ref{fig:step} shows the step from level $\ell$ to level $\ell+1$. The
$m$ classes $V_i$ at level $\ell+1$ are the
\emph{parents}. For each sample we build a prefix in rounds. For every available
test $T$, the tests added in a round must together eliminate at least as many hypotheses as $T$ would, in a fixed fraction
of the parents, which may depend on $T$. Section~\ref{sec:selection} supplies this choice with a certificate. The error classes of the parents are the \emph{children}. Many of them fit a given
small test, but (F) asks that \emph{almost all} of them do. So we discard children
until (F) holds, without losing the gain in (D). We call this \emph{screening}.

\section{Selecting Tests Stably}\label{sec:selection}
Fix a finite set $\Omega$ of tests and an index set $I$ of size $m>0$.
Each test $T\in\Omega$ has a nonnegative integer rank $r_i(T)$ for each
$i\in I$. In the application this is the number of hypotheses of $V_i$
that $T$ eliminates together with the prefix built so far. We need one
selection rule for every nonempty set
$\mathcal T\subseteq\Omega$ of available tests. A few selected tests will extend the prefix. Others
are retained only so that the selection does not change on deletion. Let $W(Z,T)=\{i:r_i(Z)\ge r_i(T)\}$ be the indices where
$Z$ matches or beats $T$.

One maximizer per rank would give up to $m$ tests, which is too many for our
induction. Instead, we want a constant number of tests such that each available $T$
is matched or beaten by \emph{one} of them, which may depend on $T$, in a
constant fraction of the ranks. This is Lemma~\ref{lem:compare}. A first game
yields a stable set of tests, the \emph{anchors}, whose number is exponential
in $m$. A second game thins them to at most $512$.

\subsection{Certifying a Majority Comparison}

We encode majority comparison as a bilinear form. Its dimension depends only on
the number of scores and bounds how many tests certify a choice.
Let $\sigma=2\nu+1$ be odd, and let each element $T$ of a
finite set $\Omega$ have nonnegative integer scores
$t_1(T),\ldots,t_\sigma(T)$. Put $w_J(T)=\prod_{i\in J}(\nu+2)^{t_i(T)}$ for
a set $J$ of score indices, and write $J^c$ for its complement. Let the vector
$\phi(T)$ consist of the $\Delta=2\binom{2\nu+1}{\nu}$ numbers $w_J(T)$
with $|J|\in\{\nu,\nu+1\}$, divided by their sum. For
$u,v\in\mathbb R^\Delta$ define
\[
 B(u,v)=\sum_{|J|=\nu+1}u_Jv_{J^c}-\sum_{|J|=\nu}u_Jv_{J^c}.
\]

\begin{lemma}[Comparison form]\label{lem:skew}
The bilinear form $B$ is skew, that is, $B(u,v)=-B(v,u)$. If
$t_i(Z)>t_i(T)$ for at least $\nu+1$ indices $i$, then
$B(\phi(Z),\phi(T))>0$.
\end{lemma}
\begin{proof}
Exchanging $u$ and $v$ and replacing each $J$ by its complement exchanges
the two sums. So $B$ is skew. Up to a positive factor,
$B(\phi(Z),\phi(T))$ is the sum of $w_J(Z)w_{J^c}(T)$ over $|J|=\nu+1$
minus the same sum over $|J|=\nu$. Given $J$ with $|J|=\nu$, choose an
index $i\notin J$ with $t_i(Z)>t_i(T)$. Moving $i$ into $J$ multiplies the
summand by at least $\nu+2$. Each set of size $\nu+1$ arises in this way
from at most $\nu+1$ sets $J$. So the first sum is at least
$(\nu+2)/(\nu+1)$ times the second, which is positive.
\end{proof}

A majority of scores need not define an order. In the rankings $abc$, $bca$,
$cab$ a majority prefers $a$ to $b$, $b$ to $c$ and $c$ to $a$. But some
mixture of the available tests is beaten by none of them on average. For the payoff
given by the majority margin these are the maximal lotteries of \citet{fishburn}. We
use the payoff $B$. There can be several such mixtures, and a deletion can create new ones.
A small quadratic term makes the equilibrium point unique, as in strictly concave
games \citep{rosen}. The first sparse representation of this point is then a
certificate.

\begin{lemma}[Certified equilibrium]\label{lem:mix}
Let $\phi:\Omega\to\mathbb R^\Delta$ be a map on a finite set, $B$ a skew
bilinear form on $\mathbb R^\Delta$ and $\lambda>0$. For every nonempty
$\mathcal T\subseteq\Omega$ exactly one point
$\pi=\pi(\mathcal T)$ in the convex hull of $\phi(\mathcal T)$ satisfies
\begin{equation}\label{eq:eq}
 B(\phi(T),\pi)+\lambda\langle\phi(T)-\pi,\pi\rangle\ge0
 \qquad(T\in\mathcal T).
\end{equation}
Some map $\mathcal A$ certifies $\pi$, where each $\mathcal A(\mathcal T)\subseteq\mathcal T$ has at most one element more than the
dimension of the affine hull of $\phi(\Omega)$, and $\pi(\mathcal T)$ lies in the convex hull of its image.
\end{lemma}
\begin{proof}
Let $\Pi$ be the convex hull of $\phi(\mathcal T)$. As
\eqref{eq:eq} is affine in $\phi(T)$, it says that
$B(u,\pi)+\lambda\langle u-\pi,\pi\rangle\ge0$ for all $u\in\Pi$.

\emph{Uniqueness.} Let $\pi$ and $\pi'$ be two solutions. Add the condition
for $\pi$ at $u=\pi'$ and the condition for $\pi'$ at $u=\pi$. The terms
with $B$ cancel, and $-\lambda|\pi-\pi'|^2\ge0$ remains.

\emph{Existence.} A contraction argument is in Appendix~\ref{app:thin}.

\emph{Certificate.} Fix an order on the subsets of $\Omega$ of at most the stated size. Let
$\mathcal A(\mathcal T)$ be the first of them that is contained in $\mathcal T$ and has
$\pi(\mathcal T)$ in the convex hull of its image. It exists by
Carath\'eodory's theorem. Let
$\mathcal A(\mathcal T)\subseteq\mathcal T'\subseteq\mathcal T$. Then
$\pi(\mathcal T)$ lies in the convex hull of $\phi(\mathcal T')$ and
satisfies \eqref{eq:eq} for all $T\in\mathcal T'$. By uniqueness
$\pi(\mathcal T')=\pi(\mathcal T)$. The candidates for
$\mathcal A(\mathcal T')$ are among those for $\mathcal A(\mathcal T)$ and
include $\mathcal A(\mathcal T)$. So the first one is the same.
\end{proof}

\subsection{Reducing the Number of Tests}

Next we reduce the number of anchors. We state this for every large index set $J$, so that
two weak comparisons can be composed by transitivity within one index.
With indices as voters and tests as candidates this is a weak form of known
results on undominated committees \citep{elkind,jmw,six}, see Appendix~\ref{app:thin}.

\begin{lemma}[Thinning a set of tests]\label{lem:thin}
For every nonempty set of tests $\mathcal A$ there is a subset
$\mathcal A_0\subseteq\mathcal A$, $|\mathcal A_0|\le512$, such that
\[
  \begin{gathered}T\in\mathcal A,\quad J\subseteq I,\quad |J|\ge m/2\\
  \quad\Longrightarrow\quad
  \exists Z\in\mathcal A_0\quad |J\cap W(Z,T)|\ge m/4096 .\end{gathered}
\]
\end{lemma}

\subsection{Combining the Two Guarantees}

\begin{lemma}[A stable comparison]\label{lem:compare}
Fix the ranks on a finite set $\Omega$ of tests. Every nonempty
$\mathcal T\subseteq\Omega$ has subsets
$\mathcal A_0(\mathcal T)\subseteq\mathcal A(\mathcal T)$ with
\[
 |\mathcal A_0(\mathcal T)|\le512,\qquad
 |\mathcal A(\mathcal T)|\le L(m)=2\tbinom{2m+1}{m},
\]
such that each $T\in\mathcal T$ has some $Z\in\mathcal A_0(\mathcal T)$
with $|W(Z,T)|\ge m/4096$. The map $\mathcal A$ certifies $\mathcal A_0$.
\end{lemma}
\begin{proof}
Duplicate each rank and add one constant rank. A test that strictly beats
another one on more than $m/2$ ranks wins at least $m+1$ of the resulting
$\sigma=2m+1$ scores. Take $\phi$ and $B$ from Lemma~\ref{lem:skew} with
$\nu=m$. The vectors $\phi(T)$ have nonnegative entries with sum one. So
their affine hull has dimension at most $L(m)-1$, and
$\langle\phi(T)-\pi,\pi\rangle\le1$ for $\pi$ in their convex hull. Let
$\beta>0$ be the least value of $B(\phi(T),\phi(Z))$ over all pairs in
$\Omega$ for which $T$ wins at least $m+1$ scores against $Z$, or one if
there is no such pair.

Apply Lemma~\ref{lem:mix} to the form $-B$ with $\lambda=\beta/2$. It gives $\pi$ and a set
$\mathcal A=\mathcal A(\mathcal T)$ of at most $L(m)$ anchors with
\[
 B(\phi(T),\pi)\le\lambda\langle\phi(T)-\pi,\pi\rangle\le\lambda<\beta
 \qquad(T\in\mathcal T).
\]
For every $T\in\mathcal T$ some anchor $Z$ has $|W(Z,T)|\ge m/2$.
Otherwise $T$ would win at least $m+1$ scores against every anchor. As
$\pi$ is a convex combination of the vectors $\phi(Z)$, $Z\in\mathcal A$,
this would give $B(\phi(T),\pi)\ge\beta$.

Let $\mathcal A_0$ be the subset of $\mathcal A$ in Lemma~\ref{lem:thin},
chosen as a fixed function of $\mathcal A$ and the ranks. Apply that lemma
to $Z$ with $J=W(Z,T)$. It gives some $Z'\in\mathcal A_0$ with
$|W(Z,T)\cap W(Z',Z)|\ge m/4096$. By transitivity of each rank
comparison these indices lie in $W(Z',T)$. Neither $\beta$ nor the fixed order that defines
$\mathcal A$ in Lemma~\ref{lem:mix} depends on $\mathcal T$. So by this lemma $\mathcal A$ certifies $\mathcal A_0$.
\end{proof}

The two sizes must be kept apart. If all certifying tests entered the prefix, the size of
the next tests would depend on $m$, which the induction forbids.

\section{The Dimension Step}\label{sec:general}

\subsection{Choosing the Parameters}

Assume the induction claim at level $\ell$ with $s,q,c$. The parameters of the step in
Table~\ref{tab:param} are chosen such that at most $2m$ children shatter any given $\ell$-set and at
least $2qm$ fit every test we need. The ratio is the
tolerance $1/q$ in (D). A number $N$ as in
the table exists because $(1-\varepsilon)^N$ decays exponentially. Since
$a=2^{23}qsN$, its choice means that
\begin{equation}\label{eq:N}
 a(1-\varepsilon)^N<2q .
\end{equation}
At level $\ell+1$ assume (F) with test size $s'$ and (D) with tolerance
$1/q'$ for sets of size $\ell+1$. The tolerance in (F) is $\varepsilon$ at
every level. Write $V_i(P)$ for the hypotheses of $V_i$ fitting $P$. Here and in $P\cup T$
the order of a prefix $P$ plays no role.

\begin{table}[tb]
\caption{Parameters of the step from level $\ell$, with $s$ and $q$, to
level $\ell+1$, with $s'$ and $q'$. Here $\varepsilon=1/8192$. Only $L(m)$
depends on the number $m$ of parents.}
\label{tab:param}
\centering
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Value & Role\\
\midrule
$R$ & $16384\,q$ & Number of rounds\\
$N$ & least integer $N\ge1$ with & Bound on\\
 & $2^{22}sN(1-\varepsilon)^N<1$ & \ \ screening steps\\
$p$ & $sN$ & Test size in a round\\
$a$ & $512Rp$ & Bound on prefix length\\
$s'$ & $a+1$ & New test size\\
$q'$ & $a$ & New tolerance is $1/q'$\\
$L(m)$ & $2\binom{2m+1}m$ & Tests that certify a round\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Building a Common Prefix}

For a sample $S$ start with an empty ordered prefix $P$. At each of
$R$ rounds let $\Omega$ consist of all sets $T\subseteq X\times\{0,1\}$ with at
most $p$ elements. The available tests are those contained in $S$, including the
empty set. Use ranks
\[
 r_i(T)=|V_i|-|V_i(P\cup T)|.
\]
The ranks, and with them $\phi$, $\beta$ and all orders in
Section~\ref{sec:selection}, depend on $P$ but not on $S$.
Apply Lemma~\ref{lem:compare}. Append the union of the at most $512$
selected tests to
$P$ in a fixed order, skipping duplicates, to get $Q$. For every available
$T$, at least $m/4096$ indices $i$ satisfy
\begin{equation}\label{eq:win}
  |V_i(Q)|\le |V_i(P\cup T)|.
\end{equation}
Indeed $Q$ contains $P$ and a test at least as good as $T$ on these
indices. In each round the prefix grows by at most $512p$, so the final
prefix $C$ has length at most $a$.

Let $K_1(S)$ be the union of all anchors of all rounds. It has at most
$RL(m)p$ elements and certifies $C$. To see this, let
$K_1(S)\subseteq U\subseteq S$. In the first round the tests available in
$U$ are among those available in $S$ and include the anchors. By
Lemma~\ref{lem:compare} the anchors and the selected tests are the same for
$U$ and $S$. So both continue with the same $P$. Induction over the rounds
gives the same prefix and $K_1(U)=K_1(S)$.

\subsection{Counting Children by Their First Error}

Group samples by the resulting ordered prefix $C$. Every sample in
the group contains $C$. For each $i$ and each element $z$ of $C$,
form a child $V_{i,z}$ consisting of those hypotheses in $V_i$ whose
first error on $C$ is at $z$. Hypotheses fitting all of $C$ belong to no child,
like the row None of Table~\ref{tab:first}. This loses nothing, because the claim
at level $\ell$ asks only for (F) and (D).
We count the children by their indices $(i,z)$, including empty
children and repeated classes.
The variable locations are those of the group with prefix
$C$, before any screening.

\begin{lemma}[Two counts for first errors]\label{lem:errors}
Each $\ell$-point set is shattered by at most $2m$ children. Each nonempty
test $T$ of size at most $p$ contained in the variable part of a sample
in this group is fitted by at least $2qm$ children.
\end{lemma}

The second count is the exchange of Section~1. In many parents a round eliminates at least as many
hypotheses as $T$ would, and some hypothesis that $T$ would eliminate survives. So the round must eliminate one that fits
$T$. Different rounds give different children. No child has to fit every test. The size $p$ allows for the
union of the tests in the screening.

\begin{proof}[Proof of Lemma~\ref{lem:errors}]
\emph{Shattering count.} Fix an $\ell$-point set $D$. In each parent, charge
every child shattering $D$ except the last such child to its error
$z=(x,y)$. The later child always fits $z$ and the earlier
one always fails it. Thus $x\notin D$, and together they realize every
labeling of $D\cup\{x\}$. For each $z$, at most $m/q'$ parents can do
this by (D) at level $\ell+1$. The count is at most $m+|C|m/q'\le2m$.

\emph{Fitting count.} Fix $T$ and a sample $S$ giving it. Choose
$(x,y)\in T$. A sample in the group contains $(x,1-y)$ and all of $C$.
By (F) applied to these at most $a+1$ examples, all but
at most $\varepsilon m$ parents contain a hypothesis fitting $C$ and
failing $T$.
Consider the rounds for $S$. In every round at least
$m/4096-\varepsilon m=\varepsilon m$ parents have such a witness and satisfy
\eqref{eq:win}. For each such parent the witness belongs to
$V_i(Q)\setminus V_i(P\cup T)$, so $V_i(P\cup T)\setminus V_i(Q)$ is
nonempty as well. A hypothesis in it fits $T$ and
has its first error in $Q\setminus P$. This first error persists when
the prefix grows. Distinct rounds give distinct first errors
for each parent. We obtain at least $R\varepsilon m=2qm$ children fitting
$T$.
\end{proof}

\subsection{Restoring Both Fractions}

If all variable parts are empty, retain nothing more and use the fixed
predictions. Otherwise a singleton in some variable part shows that even the
empty test has at least $2qm$ fitting children. Work with the variable
parts.

The screening procedure is defined on every restricted sample $S'$,
whether or not it comes from the group. Start with $T^*=\varnothing$.
A child survives if it fits $T^*$. Whenever a test $T\subseteq S'$ of
size at most $s$ would remove more than an $\varepsilon$ fraction of the
survivors upon replacing $T^*$ by $T^*\cup T$, choose the first such test
in a fixed order and make this replacement. Each one removes a
survivor, so the procedure stops.

If $S'$ comes from the group, it stops after fewer than $N$ replacements.
Suppose not, and consider the first $N$ of them. Of the at most $ma$ children
at most $ma(1-\varepsilon)^N<2qm$ survive, by \eqref{eq:N}. But
$T^*$ is a nonempty test with $|T^*|\le sN=p$, so at least
$2qm$ children fit it by Lemma~\ref{lem:errors}.

So for such $S'$ the final set $T^*(S')$ has size at most $p$. For every $S'$ it
certifies itself. Indeed,
let $T^*(S')\subseteq U\subseteq S'$. As long as the earlier choices for $U$
and $S'$ agree, the test chosen for $S'$ is available in $U$, and no earlier
eligible test is. The procedure also stops at the same point.

Group the restricted samples by $T^*$ and keep only the surviving
children, restricting each to its hypotheses fitting $T^*$. Their
number $j$ satisfies $2qm\le j\le ma$. In this group at most $\varepsilon j$ restricted classes miss a given test of size
at most $s$ in any sample, by termination. At most $2m\le j/q$ classes shatter any given
$\ell$-set, since restriction cannot create shattering. These are precisely
(F) and (D) at level $\ell$.

\subsection{What the Encoder Sends}

Use the inductive rule in each group and restore the fixed labels. By the
grouping argument of Section~\ref{sec:model}, applied to $C$ and to $T^*$,
we have proved the claim at level $\ell+1$ with $s'$, $q'$ and the budget
\begin{equation}\label{eq:cost}
 c_{\ell+1}(m)=RL(m)p+p+\max_{0\le j\le ma}c_\ell(j).
\end{equation}
The three terms pay for the set $K_1$ of the anchors of all rounds, the screening
set $K_2=T^*$ and the retained set $K_3$ of the inductive rule. The maximum
covers every possible number $j$ of survivors.
The decoder recovers all three sets by running the rule on their union.

\subsection{From Finite Domains to the Main Theorem}\label{sec:passage}

\paragraph{Arbitrary domains.}
For finite $\Hc$ identify two locations if every $h\in\Hc$ has the same value at both. This leaves a finite
domain. For a sample $S$ let $\bar S$ be its image there. For each element of the retained set of
$\bar S$ retain its first preimage in $S$, in a fixed order. Deleting others
changes neither these preimages nor the retained set of the image (Appendix~\ref{app:thin}).

\paragraph{Arbitrary classes.}
\citet{bdl} proved that a class has a compression scheme of size $k$ if
every finite subspace has one. \citet{kal} gives a proof by ultralimits.
We use this argument and check that the retained set survives.
For every finite subclass $G\subseteq\Hc$ choose a rule $(\kappa^G,g^G)$ at
the common budget $f(d)$. On the set of
finite subclasses take an ultrafilter
$\mathcal U$ containing all tails $\{G:G_0\subseteq G\}$ for finite
$G_0$. It exists since finitely many tails share a member, the union
of their sets $G_0$.

A finite set $S$ has finitely many subsets $K$. The corresponding sets
$\{G:\kappa^G(S)=K\}$ partition all finite subclasses, so exactly one of them
belongs to $\mathcal U$. Let $\kappa(S)$ be this $K$. Let $g_S(x)=1$
exactly if $\{G:g^G_S(x)=1\}\in\mathcal U$.

Let $S$ be realized by $h\in\Hc$ and let
$\kappa(S)\subseteq U\subseteq S$. The subclasses $G$ with $h\in G$ and
$\kappa^G(S)=\kappa(S)$ form a set in $\mathcal U$. For each of them
$|\kappa(S)|\le f(d)$, $g^G_S$ fits $S$, $\kappa^G(U)=\kappa(S)$ and
$g^G_U=g^G_S$. In the limit $g_S$ fits $S$,
$\kappa(U)=\kappa(S)$ and $g_U=g_S$. So $(\kappa,g)$ serves all
realizable samples at budget $f(d)$. This proves the Main Theorem. \qed

\section{Consequences and Limitations}\label{sec:limits}

\subsection{Exact Unlearning}\label{sec:unlearn}

If retained examples are deleted, others may have to enter. How many must be stored to find them?

\begin{proposition}[Few deletions]\label{prop:delete}
Let $S$ be a finite labeled set, and let $(\kappa,g)$ be a rule such that
\eqref{eq:rule} and $|\kappa(S')|\le k$ hold at every $S'\subseteq S$. Let $r\ge0$.
\begin{conditions}
\item[\textup{(a)}] The sets $D\subseteq S$ with $|D|\le r$ give at most $(k+1)^r$
different predictors $g_{S\setminus D}$.
\item[\textup{(b)}] There is a \emph{core} $C_r\subseteq S$ of at most $k(k+1)^r$
examples with $g_{C_r\setminus D}=g_{S\setminus D}$ whenever $D\subseteq S$ and $|D|\le r$.
\end{conditions}
In particular, let $\vc(\Hc)\le d$. Then the learner $g_S=\rho(\kappa(S))$ of the
Main Theorem has these properties with $k=f(d)$ for every realizable $S$ and every
$r$.
\end{proposition}
\begin{proof}
Call $D'\subseteq S$ a \emph{node} if $D'=\varnothing$, or if $D'=D''\cup\{z\}$ for a node
$D''$ with $|D''|<r$ and some $z\in\kappa(S\setminus D'')$. There are at most
$1+k+\dots+k^r\le(k+1)^r$ nodes. Let $D\subseteq S$ and $|D|\le r$. Start at the node
$\varnothing$. While the current node $D'$ has some
$z\in\kappa(S\setminus D')\cap D$, move to $D'\cup\{z\}$. This walk stays inside $D$ and
ends at a node $D'$ with
$\kappa(S\setminus D')\subseteq S\setminus D\subseteq S\setminus D'$. By
\eqref{eq:rule}, $g_{S\setminus D}=g_{S\setminus D'}$. This proves (a). Let $C_r$ be the
union of the sets $\kappa(S\setminus D')$ over all nodes $D'$. Then
$\kappa(S\setminus D')\subseteq C_r\setminus D\subseteq S\setminus D'$, and
\eqref{eq:rule} gives $g_{C_r\setminus D}=g_{S\setminus D'}$. This proves (b).
\end{proof}

So a system can store $C_r$ in place of $S$ and serve any $r$ deletions, also one after
another (Appendix~\ref{app:delete}). On realizable data the node count, classical for LP-type
problems, and Theorem~\ref{thm:two} give $|C_r|\le r+1$ for $d=1$ (Figure~\ref{fig:line}). A sharper count gives
$|C_1|\le62\cdot65/2=2{,}015$ for $d=2$.

We give no practical method for $d\ge2$, and for $d\ge3$ the bound exceeds all real data sets.
For a constant error at a fixed confidence, $O(d)+r$ random examples suffice for i.i.d.\ data that are
independent of the deletions (Appendix~\ref{app:delete}).

\paragraph{A characterization.}
Proposition~\ref{prop:delete} gives one direction of the equivalence in the introduction. The other one is a classical count and needs only
$r=0$. If $\Hc$ shatters $n$ points, each of their $2^n$ labelings is a realizable sample,
and a core of at most $M$ examples determines the predictor, hence all $n$ labels. So
$2^n\le(2n+1)^M$, which bounds $n$. To decide if deletions make an unrealizable
$S$ realizable can need much more memory \citep[Theorem~3.5]{cherap}.

\subsection{Four Transfers}

The graph dimension of a class $\mathcal C\subseteq Y^X$ is the VC
dimension of the binary functions $(x,y)\mapsto{\bf1}\{h(x)=y\}$ with
$h\in\mathcal C$. The pseudo-dimension of a class
$\mathcal C\subseteq\mathbb R^X$ is the VC dimension of the functions
$(x,\theta)\mapsto{\bf1}\{h(x)\le\theta\}$. Given sets
$\Gamma(x)\subseteq X$ of perturbations, a predictor is \emph{robustly
correct} on $S$ if it predicts $y$ on all of $\Gamma(x)$ for every
$(x,y)\in S$. As in the Main Theorem, a \emph{stable scheme of size $k$}
retains at most $k$ examples of each sample of the stated kind, and the same set
after any discarded examples are deleted.

\begin{theorem}[Consequences]\label{thm:cons}
Take $f$ from the Main Theorem.
\begin{conditions}
\item[\textup{(a)}] For every nonempty label set $Y$, each
$\mathcal C\subseteq Y^X$ of graph dimension at most $d$ has a stable scheme
of size $f(d)$ whose predictor fits every realizable sample.
\item[\textup{(b)}] Each $\mathcal C\subseteq\mathbb R^X$ of
pseudo-dimension at most $d$ has a stable scheme of size $f(d)$ whose
predictor fits every realizable sample exactly.
\item[\textup{(c)}] Let $\vc(\Hc)\le d$ and let $\Gamma(x)\subseteq X$ be
arbitrary sets. There is a stable scheme of size $f(d)$ whose predictor is
robustly correct on every sample on which some $h\in\Hc$ is robustly
correct.
\item[\textup{(d)}] Let $\vc(\Hc)\le d$. There is a deterministic map from
finite sequences of labeled examples to pairs of a predictor and a set of
credited examples of the sequence. Deleting an entry whose example is not
credited never changes the pair. On realizable sequences the predictor fits
the sequence, and at most $f(d)$ distinct examples are credited. If $d\ge2$, this
bound on the credits holds on every sequence.
\end{conditions}
\end{theorem}

The proofs are in Appendix~\ref{app:cons}. Parts (a) to (c) apply the binary
scheme to an enlarged sample, as \citet{ahr} do. From stable binary schemes they obtain robust schemes for perturbation sets of bounded size (their
Theorem~5.4) and stable schemes for finitely many
labels (Theorem~3.7), and for infinite label sets and exact regression if the binary scheme also serves
certain infinite samples. New here are the binary schemes and an ultrafilter limit that needs
only finite samples. The proof of (b) turns stable binary schemes of size $f(d)$ into stable exact regression schemes of the same size.
This settles the stable case of their Open Problem~4.6(1), which asks for $O(f(d))$.
Without stability much smaller schemes are known, also for this problem (Appendix~\ref{app:cons}).

By \citet[Example~2.1]{livni}, a stable scheme is a counterfactual credit attributor with both error
parameters zero. So is (d). They
learn every VC class with $O(d\log n)$ credited examples and ask if this number can be independent of
$n$. As they note, for one error level and confidence one can credit the
first examples, as many as the sample complexity. Our number depends on $d$ alone, and one
map serves all levels. So the answer is yes
if measurability holds (Appendix~\ref{app:credit}), but $f(d)>d\log n$ for realistic $n$.

\subsection{Size of the Bound and Limits}

\paragraph{The size of the bound.}
Let $a_\ell$ be the number $a$ of Table~\ref{tab:param} in the step from level $\ell$. The
next step has $s=a_\ell+1$ and $q=a_\ell$. Since $a=2^{23}qsN$ and $N=\Theta(\log(2s))$, we have
$a_{\ell+1}=\Theta(a_\ell^2\log a_\ell)$, so $a_\ell$ is doubly
exponential in $\ell$. One parent at level $d+1$ gives up to $a_d\cdots a_2$ classes at level two.
The certificates of Lemma~\ref{lem:compare} are exponential in this number, hence the third
exponential. With certificates of size independent of
$m$ the bound would be doubly exponential, but this induction needs some growth with $m$
(Appendix~\ref{app:lower}).

\paragraph{Small dimension.}
Appendix~\ref{sec:two} proves more for $d\le2$.
\begin{theorem}[Small dimension]\label{thm:two}
On every domain, each binary class with $\vc(\Hc)\le1$ has a scheme as in the
Main Theorem of size one, and each binary class with $\vc(\Hc)\le 2$ has one
of size $62$.
\end{theorem}
For $d=2$ and finite $\Hc$ the proof compares locations instead of tests. The rule first retains a subset of at most
$13$ examples that the fewest hypotheses fit, with ties broken by a fixed order. This subset determines the label at some locations.
At most $1+10$ further examples settle more locations and split the rest into two parts. For each part the examples
retained so far determine five hypotheses that agree with each other on the part, and five scores of each location. The scores count
some of the hypotheses that disagree with the five there. If the sample disagrees with the five at one location of a part and agrees at
another, then at least three scores are larger at the first, or no sample with the same first subset disagrees with the five at both.
The rule checks the second case directly. So a majority comparison as in Section~\ref{sec:selection} finds the labels in each part, and at most $19$
examples certify it. The sum is $13+1+10+{2\cdot19}=62$.

\paragraph{The gap.}
For $d\ge1$ and $M=\binom d{\lfloor d/2\rfloor}$, the functions $x\mapsto{\bf1}\{x_j\ge t\}$ with $j\le M$ on a
grid in $M$ dimensions form a class of VC dimension at most $d$ \citep{gey,wu}. By
Theorem~\ref{thm:grid} in Appendix~\ref{app:lower}, every $f$ that bounds stable compression for all finite
classes of VC dimension at most $d$, even if only the predictor is fixed,
satisfies
\begin{equation}\label{eq:gap}
 \tbinom{d}{\lfloor d/2\rfloor}
 \le (2f(d)+1)\lceil f(d)/2\rceil .
\end{equation}
So $\Omega(2^{d/2}/d^{1/4})$ examples are needed, as in
\citet{wu}. \citet[Theorem~12]{yg} prove a slightly stronger inequality (Appendix~\ref{app:lower}). The smallest upper bound that we know for large $d$ is the size $2^{O(d2^d)}$ of \citet{hsstable}, who
leave open whether $2^{\mathrm{poly}(d)}$ suffices.

\paragraph{Data that are not realizable.}
For every nonempty class of VC dimension at most
$d$ one stable rule fits all finite samples without contradictory labels. If the best hypothesis makes $e(S)$ errors on $S$, the rule
retains at most $(1+e(S))f(d)$ examples for $d\ge2$ and $1+2e(S)$ for $d\le1$
(Theorem~\ref{thm:all}).

\paragraph{Limits.}
Sample complexity does not improve, as optimal learners have risk $O((d+\log(1/\delta))/n)$
\citep{hanneke}. For fixed $d$ a scheme of size $f(d)$ for a finite class given as a list can be
computed in polynomial time (Appendix~\ref{app:time}), with
exponents far too large for use. For infinite classes, and to order an arbitrary domain, the proof uses choice. For infinite classes on uncountable
domains we claim no measurability, and so no risk bound.
All theorems, lemmas and propositions of this paper except the Running Time Theorem of
Appendix~\ref{app:time} are verified in Lean~4 \citep{lean,mathlib} with the public library of
\citet{wu}, see Appendix~\ref{app:guide}.

\section*{Impact Statement}
This work concerns the existence of certificates for the predictions of
a learner. Their size is bounded in terms of the VC dimension, but for dimension three and
higher the bound is far too large for practical use. Stability here guarantees
invariance only when discarded observations are deleted. The decoder
receives the labels of retained examples. The result therefore offers no
assurance that their labels stay private or that removing those examples
would leave predictions unchanged. The core of Proposition~\ref{prop:delete}
consists of training examples as well, and an example that must be forgotten has
to be removed from it, too.

\section*{AI Disclosure Statement}
The author chose the research question, set the goals and the
requirement of formal proofs in Lean, directed the work throughout,
contributed ideas and feedback on the way to the results, and
decided which results to include and how to present them. The author used
generative AI systems extensively as tools. In semi-autonomous runs, these
tools were used to explore proof strategies, to find and develop the
mathematical arguments and their proofs, to write and debug the Lean
formalization and the verification scripts, to search and compare
related work, and to draft and revise the manuscript. Separate runs
that had not written the respective part were used to try to refute
the proofs, to compare the formal with the printed statements and the
citations with their sources, and to review the paper. Checks included testing finite cases with exact
programs, rebuilding the Lean library from source, auditing axiom
dependencies and replaying proof terms in an empty Lean kernel
environment. The kernel verifies formal statements. It does not verify
that they agree with the printed ones. The author also checked all
content personally and takes full responsibility for it, including
all claims, proofs, code, results and references.

\bibliography{references}
\bibliographystyle{icml2027}
\clearpage
\onecolumn
\appendix
\raggedbottom
\section{Details of the Main Proof}\label{app:thin}

\subsection{Existence in Lemma~\ref{lem:mix}}
We show that some $\pi$ in the convex hull $\Pi$ of $\phi(\mathcal T)$ satisfies
$B(u,\pi)+\lambda\langle u-\pi,\pi\rangle\ge0$ for all $u\in\Pi$.
Write $B(u,v)=\langle u,Ev\rangle$ with a skew matrix
$E$, so that $\langle Ev,v\rangle=0$. The square of the length of $v-\tau(Ev+\lambda v)$ is
$(1-\tau\lambda)^2|v|^2+\tau^2|Ev|^2$. So for small $\tau>0$ the linear map
$v\mapsto v-\tau(Ev+\lambda v)$ is a contraction, and so is its composition with the nearest-point
projection onto $\Pi$. Its fixed point $\pi$ satisfies
$\langle E\pi+\lambda\pi,u-\pi\rangle\ge0$ for all $u\in\Pi$. This is
the condition, because $\langle E\pi,\pi\rangle=0$.

\subsection{Thinning a Set of Tests}
This is a short proof of Lemma~\ref{lem:thin}. Theorem~1 of \citet{six} at $\alpha=1/4$ gives the lemma with $19$ tests and the
fraction $1/76$. We use the notation of Section~\ref{sec:selection}.
If $r_i(Z)=r_i(T)$, then $i$ lies in both $W(Z,T)$ and $W(T,Z)$.
\begin{proof}[Proof of Lemma~\ref{lem:thin}]
Play the finite game with rows $Z\in\mathcal A$, columns $(T,J)$ with
$T\in\mathcal A$, $J\subseteq I$ and $|J|\ge m/4$, and payoff
$|J\cap W(Z,T)|$ to the row player.
For any distribution on columns draw $(T,J),(T',J')$ independently
from it. The payoff of $T'$ against $(T,J)$ and the payoff of $T$
against $(T',J')$ sum to at least $|J\cap J'|$.
Writing $u_i=\Pr(i\in J)$ gives
\[
  2\,\mathbb E |J\cap W(T',T)|\ \ge\ \sum_i u_i^2
  \ \ge\ \frac{(\sum_i u_i)^2}{m}\ \ge\ \frac m{16}.
\]
Thus some row earns at least $m/32$ in expectation. By the minimax theorem
a single distribution $\mu$ on $\mathcal A$ earns at least $m/32$ against
every column.

For each $i$, define $\theta_i$ to be the largest attained rank for which
\[
 \Pr_{Z\sim\mu}\big(r_i(Z)\ge\theta_i\big)\ \ge\ 1/64.
\]
For any $T\in\mathcal A$, the set
$I_T=\{i:r_i(T)>\theta_i\}$ has size less than $m/4$. Otherwise the column
$(T,I_T)$ would give expected payoff at most $m/64$ by maximality of each
$\theta_i$. This contradicts the guarantee $m/32$ against every column.

Call $i$ covered by $Z$ if $r_i(Z)\ge\theta_i$. While more than $m/8$
indices are uncovered, some test covers at least $m/512$ new ones
by averaging under $\mu$. At most $512$ choices suffice. For any
$T,J$ in the assertion, removing $I_T$ and the uncovered indices from $J$
leaves at least $m/8$ indices. Each belongs to $W(Z,T)$ for some
chosen $Z$. One choice therefore accounts for at least $m/4096$.
\end{proof}

\subsection{Finite Classes on Arbitrary Domains}
We check the first step of Section~\ref{sec:passage}. Let $\Hc$ be finite. Collapse locations with identical membership
signatures $(h(x))_{h\in\Hc}$, and choose one representative per signature.
Every shattered set of signatures lifts to a shattered set of
representatives. For a sample $S$ let $\bar S$ be its image. Fix a linear
order on $X\times\{0,1\}$. For each element of the retained set of $\bar S$
retain its first preimage in $S$. If
$\kappa(S)\subseteq U\subseteq S$, then $\bar U$ lies between the retained
set of $\bar S$ and $\bar S$. So both images have the same retained set and
the same predictor. A first preimage in $S$ that lies in $U$ is also first in
$U$. Hence $\kappa(U)=\kappa(S)$.

\section{Small Dimension}\label{sec:two}
This appendix proves Theorem~\ref{thm:two}. The proof does not use the induction of Section~\ref{sec:general}.

\subsection{Dimension One}

The scheme is due to \citet[Section~2.1]{bendavid}, and
\citet[Section~8]{zrl} observe that its choice survives deletions. For finite classes the order compression schemes of size one of
\citet[Corollary~4]{darnstaedt} are stable, too, if a fixed order breaks ties (Appendix~\ref{app:further}). We include the
short argument. We may
assume that $\Hc$ is not empty. Fix a linear order on $X$ and some
$h_0\in\Hc$. Put
$D_x=\{h\in\Hc:h(x)\ne h_0(x)\}$. For two locations $x,y$ the hypothesis
$h_0$ lies in neither $D_x$ nor $D_y$. Since $\{x,y\}$ is not shattered, one of
$D_x\cap D_y$, $D_x\setminus D_y$ and $D_y\setminus D_x$ is empty. So $D_x$ and
$D_y$ are nested or disjoint.

For a realizable sample $S$ let $P$ be the set of its locations whose label
differs from $h_0$. If $P$ is empty, retain nothing and predict $h_0$.
Otherwise the sets $D_x$ with $x\in P$ have a common member and hence form a
chain. Retain the example at the first $x^*\in P$ for which $D_{x^*}$ is
smallest, and predict the opposite of $h_0(x)$ exactly if
$D_{x^*}\subseteq D_x$. This is correct on $P$. At any other location $x$ of
$S$, a hypothesis fitting $S$ belongs to $D_{x^*}$ and not to $D_x$, so the
prediction $h_0(x)$ is correct. After deletion of other examples $x^*$ is still
the first location with a smallest set.

One example is necessary for some of these classes. A class with two
hypotheses has no scheme of size zero.

\subsection{Dimension Two: Key Examples}

\paragraph{The idea.}
Let $X$ and $\Hc$ be finite. The \emph{key} of a sample is its subset of at most $13$ examples that the
fewest hypotheses fit, with ties broken by an order. A location is \emph{ambiguous} if both labels occur there in
samples with this key. At the other locations the key determines the label. We retain the key, the first
example $e$ at an ambiguous location, and at most ten further examples at ambiguous locations. For each key example
choose a \emph{reference}, a hypothesis that errs at this key example and at $e$ and is right on the rest
of the key. The further examples fix the label at some ambiguous locations and split the others into
two \emph{cells}, such that in each cell five of the references agree at every location. Call the common
label of these five negative and the other one positive.

For each of the five references we count the hypotheses that are positive at a given location and belong to
a certain set. Its members err only at the key example of this reference, or only there and at the key example of one
other of the five. A set of hypotheses with two errors is counted for one of its two references only. Take two
locations of a cell. Suppose that one sample with this key is positive at the first and negative at
the second, and that another one is positive at both. Then at least three of the five counts are larger at
the first location (Lemma~\ref{lem:scores}). The proof uses the choice of the key and that no three points are
shattered. As in Section~\ref{sec:selection} few retained positive examples certify such a comparison, here at most $19$ per
cell (Lemma~\ref{lem:test}). So a majority comparison separates the positive locations of a sample from the
negative ones that can be positive together with every retained positive location. For every other negative location
there is a retained positive location such that no sample with this key is positive at both. The rule checks
this directly. This is the compatibility test. The size is $13+1+10+2\cdot19=62$.

\paragraph{The key.}
First take finite $X$ and $\Hc$, and put $b=13$. Write $V(K)$
for the hypotheses fitting $K$. Start with the downward closed family
$\Fc$ of all realizable samples. While it is nonempty, choose $K\in\Fc$
of size at most $b$ minimizing $|V(K)|$ among these choices. We call $K$ the
\emph{key} of this step. We
process every $S\in\Fc$ containing $K$ and remove these samples, leaving a
downward closed family.

This gives a list of keys that is fixed before any sample is given. On a
sample $S$ the rule uses the first key contained in $S$ and retains it. If ties are broken by a fixed order,
this is the subset of $S$ described above (Appendix~\ref{app:time}, ``The key without a list''). If
$U\subseteq S$ still contains this key, no earlier key is contained in $U$, so $U$ is
processed at the same step. This extends the
ordered selection idea in~\citet{zrl} by allowing a stable rule inside
each step. Minimizing the version space and exchanging part of the key, as
in the next lemma, is a method from recursive teaching. See \citet{cct},
\citet[Section~3]{hu} and the earlier work cited there. We use it for partial
samples.

Call $x$ ambiguous if $K\cup\{(x,u)\}\in\Fc$ for both labels $u$.
At a nonambiguous point predict $1$ when the positive extension belongs
to $\Fc$, and $0$ otherwise. On observed nonambiguous points this is
correct by downward closure. If there is no ambiguous point, retain only the
key. Otherwise $|K|=b$.
Indeed, either labeled extension strictly shrinks $V(K)$ and would
otherwise be an eligible key. Ambiguous points are not locations of $K$.

If ambiguity occurs, number $K$ from $1$ to $b$. Let $H_D$ be the set
of hypotheses with error set exactly $D$ on $K$. Write $H_i,H_{ij}$ for
single and double errors.

\begin{lemma}[Replacement]\label{lem:replace}
Suppose $K\cup U\in\Fc$ and $U$ contains an observation at an ambiguous
location. If $D\subseteq\{1,\ldots,b\}$ and $|D|\ge |U|$, some $H_E$ with
$\varnothing\ne E\subseteq D$ contains a hypothesis fitting $U$.
\end{lemma}
\begin{proof}
Remove the observations indexed by $D$ from $K$ and add $U$. The result
belongs to $\Fc$ and has size at most $b$. Its version space has at
least $|V(K)|$ elements, whereas $V(K\cup U)$ has strictly fewer because
the opposite extension is possible. A hypothesis in the difference
has the required errors.
\end{proof}

By Lemma~\ref{lem:replace} with one observation, each $H_i$ realizes both
labels at every ambiguous point. In particular $H_i$ is not empty.

\subsection{Dimension Two: Further Examples}

Consider a step at which ambiguity occurs, with key $K$, $|K|=13$, current family $\Fc$ and
set $Y$ of ambiguous points. All samples in this subsection are processed at this step. Fix
linear orders on $X\times\{0,1\}$ and on $\Hc$. A hypothesis \emph{errs} at an example if it
does not fit it.

If $S$ has no example at a point of $Y$, retain only $K$ and predict zero on $Y$. Otherwise
let $e=(z,u)$ be the first example of $S$ at a point of $Y$. Since $H_i$ realizes both labels
at $z$, it has a member that errs at $e$. Let the \emph{reference} $f_i$ be the first such
member of $H_i$ in the fixed order. So the references depend only on $K$ and $e$. Let $V_e$
be the set of hypotheses in $\Hc$ that fit $e$, and put
\[
 c(x)=(f_1(x),\ldots,f_{13}(x))\in\{0,1\}^{13}\qquad(x\in X).
\]
Two vectors $c,c'$ \emph{cross} if all four pairs of bits occur among the pairs
$(c_i,c'_i)$. This does not change if a vector is replaced by its complement $\bar c$. A
vector is \emph{trivial} if at most one entry is $0$ or at most one entry is $1$. A trivial
vector crosses no vector.

\paragraph{The choice.}
Let $\mathcal S_1$ consist of the samples whose first example at a point of $Y$ is $e$.
Suppose that $S\in\mathcal S_j$ and that examples $e_2,\ldots,e_j$ of $S$ at locations
$x_2,\ldots,x_j$ are chosen. For $j=1$ there are none. Let $Y_j$ be the set of variable
locations of $\mathcal S_j$, and let $Q_j$ consist of all $x\in Y_j$ such that $c(x)$ is not
trivial and differs from $c(x_l)$ and from $\bar c(x_l)$ for $2\le l\le j$. If $S$ has no
example at a point of $Q_j$, the choice ends. The samples in $\mathcal S_j$ without an
example at a point of $Q_j$ form the \emph{last group} of $S$. Otherwise let $e_{j+1}$ be the
example of $S$ at a point of $Q_j$ that is fitted by the fewest members of $V_e$, and the
first such example in case of a tie. Let $\mathcal S_{j+1}$ consist of the samples in
$\mathcal S_j$ with this choice.

All samples in $\mathcal S_j$ contain $K$, $e$ and $e_2,\ldots,e_j$. So $z$ and
$x_2,\ldots,x_j$ are not variable in $\mathcal S_j$. By downward closure
$Y_{j+1}\subseteq Y_j\subseteq Y$.

\begin{lemma}[An example that few hypotheses fit]\label{lem:fewest}
Let $x\in Q_j$ be variable in $\mathcal S_{j+1}$. Then the hypotheses that fit $e$ have all
four patterns on $(x_{j+1},x)$, and $c(x)$ does not cross $c(x_{j+1})$.
\end{lemma}
\begin{proof}
Write $e_{j+1}=(y,v)$. For each label $w$ some $S_w\in\mathcal S_{j+1}$ contains $(x,w)$. It
also contains $e$ and $e_{j+1}$, and it is realizable. So $z$, $y$, $x$ are three different
points, and some member of $V_e$ fits $e_{j+1}$ and has label $w$ at $x$. Suppose that all
members of $V_e$ that err at $e_{j+1}$ have the same label $w$ at $x$, or that there are
none and $w$ is any label. Then every member of $V_e$ that fits $(x,1-w)$ also fits
$e_{j+1}$, and some member of $V_e$ fits $e_{j+1}$ and not $(x,1-w)$. So fewer members of
$V_e$ fit $(x,1-w)$ than $e_{j+1}$. But $(x,1-w)$ is an example of $S_{1-w}$ at a point of
$Q_j$, and $e_{j+1}$ was chosen in $S_{1-w}$, a contradiction. Hence $V_e$ has all four
patterns on $(y,x)$. Since $\{z,y,x\}$ is not shattered, the hypotheses that err at $e$ do not
have all four. The references err at $e$.
\end{proof}

\begin{lemma}[Ten further examples and two sets of references]\label{lem:keys}
The choice has the following properties.
\begin{conditions}
\item[\textup{(a)}] If $x\in Y_j$, then $c(x)$ crosses none of $c(x_2),\ldots,c(x_j)$.
\item[\textup{(b)}] The choice ends after at most ten examples $e_2,\ldots,e_{11}$.
\item[\textup{(c)}] Let the choice end with $e_2,\ldots,e_j$. There are disjoint sets
$C,C'\subseteq\{1,\ldots,13\}$ of five indices, which depend only on
$c(x_2),\ldots,c(x_j)$, such that at every variable location $x$ of the last group the bits
$f_i(x)$ agree for all $i\in C$ or agree for all $i\in C'$.
\end{conditions}
\end{lemma}
\begin{proof}
(a) Use induction on $j$. For $j=1$ nothing is claimed. Let $x\in Y_{j+1}$. Then $x\in Y_j$,
and $c(x)$ crosses none of $c(x_2),\ldots,c(x_j)$. If $x\in Q_j$, it does not cross
$c(x_{j+1})$ by Lemma~\ref{lem:fewest}. If $x\notin Q_j$, then $c(x)$ is trivial, or $c(x)$
or $\bar c(x)$ equals $c(x_l)$ for some $l$ with $2\le l\le j$. In the second case recall that
$x_{j+1}\in Q_j\subseteq Y_j$, so $c(x_{j+1})$ does not cross $c(x_l)$.

(b) Let $R_l=\{i\le12:f_i(x_l)\ne f_{13}(x_l)\}$. Since $c(x_l)$ is not trivial,
$2\le|R_l|\le11$. Let $l<m$. Then $x_m\in Q_{m-1}$, so $c(x_m)$ is neither $c(x_l)$ nor its
complement, and $R_l\ne R_m$. By (a), applied to $x_m\in Y_{m-1}$, the two vectors do not
cross. Replace each of them by its complement if its entry at index $13$ is $1$. Then the pair
$(0,0)$ occurs at index $13$, and the pairs $(1,0)$, $(0,1)$, $(1,1)$ occur exactly at the
indices in $R_l\setminus R_m$, $R_m\setminus R_l$ and $R_l\cap R_m$. So one of these three
sets is empty. The sets $R_l$ and the set $\{1,\ldots,12\}$ are therefore different sets with
at least two elements, any two of them nested or disjoint. Take them in order of increasing
size and start from the partition of $\{1,\ldots,12\}$ into single points. Each set is a union
of at least two current parts. Merge them. This can happen at most eleven times. So there are
at most ten sets $R_l$.

(c) A variable location $x$ of the last group lies in $Y_j$. It is a location of a sample
without an example at a point of $Q_j$, so $x\notin Q_j$. Hence $c(x)$ is trivial or equal to
some $c(x_l)$ or its complement. As in (b), no two of the vectors $c(x_l)$ cross. We find $C$
and $C'$ such that every trivial vector and every $c(x_l)$ is constant on $C$ or on $C'$.

Suppose that some $v=c(x_l)$ has at least five entries $0$ and at least five entries $1$. Let
$C$ consist of the first five indices with $v_i=0$ and $C'$ of the first five with $v_i=1$. A
vector that does not cross $v$ is constant on the zeros of $v$ or on the ones of $v$. A
trivial vector is constant outside one index, which lies outside $C$ or outside $C'$.

Otherwise each $c(x_l)$ takes one of its values at most four times. Let $J_l$ be the set of
these indices. Since $4+4<13$, some index lies outside $J_l\cup J_m$. As the vectors do not
cross, $J_l$ and $J_m$ are nested or disjoint. So the maximal sets $J_l$ are disjoint. With
the remaining single indices they form a partition of $\{1,\ldots,13\}$ into parts of at most
four elements. Take parts in a fixed order until their union $P$ has at least five elements.
Then $|P|\le8$. Let $C$ consist of the first five indices in $P$ and $C'$ of the first five
outside. Each $J_l$ lies in one part, so $c(x_l)$ is constant on $C'$ or on $C$. A trivial
vector is constant outside one index, which lies outside $C$ or outside $C'$.
\end{proof}

The count in (b) is sharp for such sets, as $\{1,2\},\{1,2,3\},\ldots,\{1,\ldots,11\}$ show.
In (c) twelve references would not suffice, because there can be three disjoint sets $J_l$ of
four elements.

\paragraph{The choice is certified.}
Let $S\in\mathcal S_j$ with the examples $e_2,\ldots,e_j$. We claim that
\begin{equation}\label{eq:further}
 K\cup\{e,e_2,\ldots,e_j\}\subseteq U\subseteq S\ \Longrightarrow\ U\in\mathcal S_j .
\end{equation}
By downward closure $U\in\Fc$, so $U$ is processed at the same step. Its examples at points
of $Y$ are among those of $S$ and include $e$, so $U\in\mathcal S_1$. Let
$U\in\mathcal S_l$ and $l<j$. The examples of $U$ at points of $Q_l$ are among those of $S$
and include $e_{l+1}$. The number of members of $V_e$ that fit an example does not depend on
the sample. So $e_{l+1}$ is chosen in $U$, too, and $U\in\mathcal S_{l+1}$. This proves
\eqref{eq:further}.

Let the choice in $S$ end with $e_2,\ldots,e_j$, and put $A(S)=K\cup\{e,e_2,\ldots,e_j\}$. If
$A(S)\subseteq U\subseteq S$, then $U\in\mathcal S_j$, and $U$ has no example at a point of
$Q_j$, because $S$ has none. So $A(U)=A(S)$, and $U$ lies in the last group of $S$. By
Lemma~\ref{lem:keys}~(b), $|A(S)|\le13+1+10$.

\subsection{Dimension Two: Five Comparisons}

Fix a set $I\subseteq\{1,\ldots,13\}$ of five indices and hypotheses $h_i\in H_i$ for
$i\in I$. In this subsection a \emph{cell} is a set of ambiguous points $x$ at each of which
the five bits $h_i(x)$ agree. For each $x$ in the cell call the common bit negative and
its opposite positive, written $0,1$ in this orientation.

For each pair $\{i,j\}\subseteq I$ call the
smaller of $i$ and $j$ its \emph{owner}. For $i\in I$ let $G_i$ be the union
of $H_i$ and all $H_{ij}$ with $j\in I$ such that $i$ owns $\{i,j\}$. Set
\[
 t_i(x)=|\{h\in G_i:h(x)=1\}| .
\]
On any ordered pair of points from the cell, $h_i$ has the pattern $00$.
Call $x,y$ compatible if $K$ together with $x,y$ both
labeled positive belongs to $\Fc$.

\begin{lemma}[Five comparisons]\label{lem:scores}
Let $x$ and $y$ be points of the cell that are observed in a sample
$S\in\Fc$ containing $K$. If both are labeled positive, they are compatible.
If $x$ is labeled negative, $y$ is labeled positive and $x,y$ are compatible,
then $t_i(x)<t_i(y)$ for at least three of the five indices $i\in I$.
\end{lemma}
\begin{proof}
The first assertion follows from downward closure. For the second,
patterns refer to the ordered pair $(x,y)$. Both $01$ and $11$ can accompany
$K$ in $\Fc$, so both occur in $V(K)$. The pattern $00$ occurs in every $G_i$.

\emph{(i) At most one $G_i$ misses $01$, and at most one misses $11$.} If $G_i$
and $G_j$ missed the same one of these patterns, then so would $H_i$, $H_j$ and
$H_{ij}$, since the owner's set contains $H_{ij}$. This contradicts
Lemma~\ref{lem:replace} with $D=\{i,j\}$.

\emph{(ii) If $G_i$ has all four patterns, every hypothesis of $\Hc$ with the
pattern $10$ errs at key index $i$.} Otherwise take this hypothesis, some
$h_j$ with $j\in I$, $j\ne i$, for the pattern $00$, and two members of $V(K)$
for $01$ and $11$. They have all four patterns and are correct at $i$. The
members of
$G_i$ err at $i$ and have all four patterns as well. So $x$, $y$ and the key
location at $i$ are shattered, contradicting $\vc(\Hc)\le2$.

Call $i$ good if $G_i$ has the pattern $01$ and not $10$. Then the hypotheses
of $G_i$ positive at $x$ form a proper subset of those positive at $y$, so
$t_i(x)<t_i(y)$. We show that at most two indices are bad, that is, not good.

\emph{Case 1: some $G_i$ has all four patterns.} Suppose that $G_j$ with
$j\ne i$ does too. A hypothesis in $G_i$ with the pattern $10$ errs at $j$ by
(ii), so it belongs to $H_{ij}$ and $i$ owns $\{i,j\}$. By symmetry $j$ owns
$\{i,j\}$, a contradiction. So no other $G_j$ has all four patterns. Let
$j\ne i$ be bad and suppose that $G_j$ has the pattern $01$. Then it has $10$,
and hence it misses $11$. By Lemma~\ref{lem:replace} some hypothesis in $H_j$
is positive at $x$. Its pattern must be $10$. But it errs only at $j$, which
contradicts (ii). So every bad $j\ne i$ misses $01$. By (i) there is at most
one such $j$.

\emph{Case 2: no $G_i$ has all four patterns.} If $i$ is bad, $G_i$ misses
$01$, or it has $00$, $01$ and $10$ and hence misses $11$. By (i) there are at
most two bad indices.
\end{proof}

It matters here that $H_{ij}$ belongs to one of the two sets only. If both
$G_i$ and $G_j$ contained $H_{ij}$, five comparisons could yield only two wins.

\subsection{Dimension Two: The Rule in the Cells}

\begin{lemma}[Compatibility test]\label{lem:test}
Fix scores $t_1,\ldots,t_{2\nu+1}:X\to\N$ and a relation $E$ on a finite domain
$X$. Let $\Fc$ be a family of labeled samples. For $S\in\Fc$ let $P$ be the set
of its positive locations. Suppose that every $S\in\Fc$ satisfies
$E(x,y)$ for all $x,y\in P$, and that $t_i(y)>t_i(x)$ for at least $\nu+1$
indices $i$ whenever $x$ is a negative location of $S$, $y\in P$ and
$E(x,y)$. Then some rule serves $\Fc$ at budget $2\binom{2\nu+1}\nu-1$ and
retains only positive examples.
\end{lemma}
\begin{proof}
For empty $P$ retain nothing and predict negative everywhere. Otherwise take
$\phi$ and $B$ from Lemma~\ref{lem:skew} for the locations in place of the
tests. Let $\beta>0$ be the least value of $B(\phi(y),\phi(x))$ over all pairs
$x,y\in X$ with $t_i(y)>t_i(x)$ for at least $\nu+1$ indices, or one if there
is no such pair. The entries of each vector $\phi(x)$ are nonnegative with sum one, so
$\beta\le1$. Apply Lemma~\ref{lem:mix} with $\lambda=\beta/2$ and
$\mathcal T=P$. This gives $\pi$.

\emph{The size of the certificate.} Let $\Delta=2\binom{2\nu+1}\nu$ be the number of
coordinates. We show that $\pi$ lies in the convex hull of at most $\Delta-1$ of the points
$\phi(x)$, $x\in P$. So the list of candidates in the proof of Lemma~\ref{lem:mix} can end at this size,
and the proof does not change. Let
$q(u)=B(u,\pi)+\lambda\langle u-\pi,\pi\rangle$. This function is affine, it is
nonnegative on $\phi(P)$ by \eqref{eq:eq}, and $q(\pi)=0$. So $q$ is zero at every point that has
a positive weight in a representation of $\pi$ as a convex combination of $\phi(P)$. Let
$n$ be the vector with $n_J=-1$ for $|J|=\nu+1$ and $n_J=1$ for $|J|=\nu$. Its entries have
sum zero. If the entries of $u$ have sum one, so do those of $u+n$, and
\[
 q(u+n)-q(u)=B(n,\pi)+\lambda\langle n,\pi\rangle=-1+\lambda\langle n,\pi\rangle<0,
\]
since the entries of $\pi$ are nonnegative with sum one and $\lambda\le1/2$. So the zeros
of $q$ with coordinate sum one form an affine space of dimension $\Delta-2$, and
Carath\'eodory's theorem gives at most $\Delta-1$ points.

\emph{The rule.} We obtain a nonempty set $\mathcal A\subseteq P$ of
at most $\Delta-1$ locations. Retain the examples at $\mathcal A$ and
predict $x$ to be positive exactly if
\[
 B(\phi(x),\pi)+\lambda\langle\phi(x)-\pi,\pi\rangle\ge0\quad\text{and}\quad
 E(x,y)\text{ for every }y\in\mathcal A.
\]
Every $x\in P$ passes by \eqref{eq:eq}. Let $x$ be a negative location with
$E(x,y)$ for every $y\in\mathcal A$. Then
$B(\phi(x),\phi(y))\le-\beta$ for these $y$, and so $B(\phi(x),\pi)\le-\beta$.
Since $\langle\phi(x)-\pi,\pi\rangle\le1$, the left side is at most
$-\beta+\lambda<0$, and $x$ is predicted negative. If one deletes examples
outside $\mathcal A$, the set of positive locations still contains
$\mathcal A$. By Lemma~\ref{lem:mix} both $\mathcal A$ and $\pi$ stay the same,
and with them all predictions.
\end{proof}

Consider the last group of a sample $S$, and take $C$ and $C'$ from Lemma~\ref{lem:keys}. The
variable locations of the last group at which the bits $f_i(x)$, $i\in C$, agree form the first
cell, with $I=C$ and $h_i=f_i$. The other variable locations of the last group form the second
cell, with $I=C'$. All these locations are ambiguous, because they lie in $Y$. In each cell
apply Lemma~\ref{lem:test} with $\nu=2$. The scores are the $t_i$ with $i\in I$, the relation
$E$ is compatibility, and the family consists of the restrictions of the samples of the last
group to the cell in its orientation. Lemma~\ref{lem:scores} verifies the hypotheses. Undo the
orientation. At an ambiguous location that is not variable in the last group predict the label
that occurs there in this group, or zero if there is none.

Let $\kappa(S)$ be the union of $A(S)$ and of the retained sets of the two cells. Each cell
costs at most $2\binom52-1=19$ examples, so
\[
 |\kappa(S)|\le13+1+10+2\cdot19=62 .
\]
The rule fits $S$. At nonambiguous points this holds by downward closure, at variable locations
of the last group by Lemma~\ref{lem:test}, and at the other ambiguous locations of $S$ because
only one label occurs there in the group. Let $\kappa(S)\subseteq U\subseteq S$. Then $K$ is
still the first key contained in $U$, and $U$ lies in the last group of $S$, as shown above. So
the cells, the orientations, the scores and the compatibility relation are the same. In each
cell the part of $U$ lies between the retained set and the part of $S$, so the retained set and
the predictions are the same. If $S$ has no example at an ambiguous point, neither has $U$. Hence
\eqref{eq:rule} holds. This proves the second part of Theorem~\ref{thm:two} for finite $X$ and
$\Hc$. The passage of Section~\ref{sec:passage} gives it in full. The rule counts
hypotheses and so makes sense for finite classes only. But every finite subclass has such a rule
with its own counts, and the limit along the ultrafilter takes no count.

\section{Proofs of the Consequences}\label{app:cons}

\subsection{Deletions}\label{app:delete}

\paragraph{Successive requests.}
Let $(\kappa,g)$, $S$, $k$ and $r$ be as in Proposition~\ref{prop:delete}, and let
$C_r(S)$ be the union of the sets $\kappa(S\setminus D)$ over all $D\subseteq S$ with
$|D|\le r$. By the walk in the proof of the proposition each of these sets is
$\kappa(S\setminus D')$ for a node $D'$. So $C_r(S)$ is the core constructed there, and
$\kappa(C_r(S)\setminus D)=\kappa(S\setminus D)$ for $|D|\le r$. If $D\subseteq S$ and
$|D|=j\le r$, then
\[
 C_{r-j}(S\setminus D)=C_{r-j}(C_r(S)\setminus D) .
\]
Indeed, for $D'\subseteq S\setminus D$ with $|D'|\le r-j$ the sets
$S\setminus(D\cup D')$ and $C_r(S)\setminus(D\cup D')$ have the same retained set, and
the second one depends only on $D'\cap C_r(S)$. So after a request the stored state can
be updated to the one that training on $S\setminus D$ with the remaining budget $r-j$
would give. \citet[Theorem~1]{jayraj} prove a repair of this kind for another rule, in which
earlier similar records exclude a record from training.

\paragraph{Only the predictor fixed.}
Parts (a) and (b) of Proposition~\ref{prop:delete} hold with the same proof for the weaker notion
of Appendix~\ref{app:lower}. Let every $S'\subseteq S$ have a support $K(S')$ with at most $k$
elements in the sense of \eqref{eq:support}. Define the nodes with $K$ in place of $\kappa$, and
let $C_r$ be the union of the sets $K(S\setminus D')$ over all nodes $D'$. The paragraph on successive requests and the paragraphs on the second count, on one deletion and on its sharpness use the fixed retained sets.

\paragraph{A second count.}
For $k,r\ge1$ the number of predictors in Proposition~\ref{prop:delete}~(a) is also at
most $(1+r/k)^k(1+k/r)^r$. This is at most $(\mathrm e(k+r)/k)^k$, so for fixed $k$ it grows only
polynomially in $r$. The first bound follows from an inequality of \citet{tuza} for the pairs
$(\kappa(S\setminus D),D)$, with one $D$ for each retained set. The proof here is the random sampling argument
of \citet{clarksonshor}. Let $R\subseteq S$ contain each example independently with
probability $p=k/(k+r)$. For each of the sets $K=\kappa(S\setminus D)$ with $|D|\le r$ fix
one such $D$. The event $K\subseteq R\subseteq S\setminus D$ has probability at least
$p^k(1-p)^r$, and it implies $\kappa(R)=K$. So these events are disjoint, and there are at
most $p^{-k}(1-p)^{-r}=(1+r/k)^k(1+k/r)^r$ sets $K$. Each of them determines its predictor by
\eqref{eq:rule}, and their union is $C_r(S)$. So $C_r(S)$ has at most
$k(1+r/k)^k(1+k/r)^r$ examples.

\paragraph{One deletion.}
In Proposition~\ref{prop:delete} the core $C_1$ has at most $k(k+3)/2$ examples. Let $K=\kappa(S)$ and
$K_a=\kappa(S\setminus\{a\})$ for $a\in K$. For $a\in S\setminus K$ we have $\kappa(S\setminus\{a\})=K$ by \eqref{eq:rule}. So
$C_1$ is the union of $K$ and the sets $K_a$. Some of the sets $K_a$ can be equal. Let $R\subseteq K$ contain exactly
one index $a$ for each different set, so that $K_a\ne K_b$ for different $a,b\in R$, and let $u=|R|\le k$. Let $a,b\in R$ be different. If $b\notin K_a$ and $a\notin K_b$, then
$K_a$ and $K_b$ are subsets of $S\setminus\{a,b\}$, and by \eqref{eq:rule} both are equal to
$\kappa(S\setminus\{a,b\})$, a contradiction. So $b\in K_a$ or $a\in K_b$, and $\sum_{a\in R}|K_a\cap K|\ge\binom u2$.
Since $uk-\binom u2$ does not decrease for $u\le k$,
\[
 |C_1\setminus K|\le\sum_{a\in R}|K_a\setminus K|\le uk-\binom u2\le k^2-\binom k2=\frac{k(k+1)}2 .
\]
With $|K|\le k$ this gives $|C_1|\le k(k+3)/2$. For the rule of size $62$ in Theorem~\ref{thm:two} this is
$62\cdot65/2=2{,}015$.

Now let $r\ge1$. An example of $C_r\setminus K$ lies in $\kappa(S\setminus D')$ for a node $D'$. Nodes are built from
$\varnothing$ by adding one element at a time. On the way to $D'$ there is a first node whose retained set contains the
example. This node is $D''\cup\{z\}$ with a node $D''$, $|D''|<r$ and $z\in\kappa(S\setminus D'')$, and
$\kappa(S\setminus D'')$ does not contain the example. By the last display for the rule on the subsets of $S\setminus D''$,
each $D''$ gives at most $k(k+1)/2$ such examples. There are at most $1+k+\dots+k^{r-1}$ nodes with fewer than $r$
elements. Hence
\[
 |C_r|\le k+\frac{k(k+1)}2(1+k+\dots+k^{r-1}) .
\]
For violator spaces of dimension $k$, in which a set can have several bases, \citet[Lemma~26]{cgls} bound by
$k\sum_{i=0}^r(k^2+k)^i$ the number of elements that lie in every basis of the set that is left after the removal of
some $r$ elements.

\paragraph{The bound for one deletion is sharp for rules.}
For all $k\ge1$ and $r\ge0$ some rule of size $k$ has a core $C_r$ with $\binom{r+k+1}k-1$ elements, which is
$k(k+3)/2$ for $r=1$. Let $S$ be the set of all words over $\{0,1\}$ with at most $k-1$ ones and at most $r$
zeros, also the empty word. Give every word the label $1$. For $T\subseteq S$ start at the empty word. If the current word
is in $T$, add the letter $1$ to its end, otherwise add $0$. Stop when the word is not in $S$. Let $\kappa(T)$ be the set
of the words of $T$ on this path, and let $g_T$ be any predictor that depends only on $\kappa(T)$. After each word of
$\kappa(T)$ the path adds a $1$, and a word of $S$ has at most $k-1$ ones, so $|\kappa(T)|\le k$. If $\kappa(T)\subseteq U\subseteq T$, the paths of $T$ and $U$
make the same choice at each word, so $\kappa(U)=\kappa(T)$ and $g_U=g_T$. Let $w\in S$, and let $D$ be the set of its
prefixes that are followed by $0$ in $w$. Then $|D|\le r$, and the path of $S\setminus D$ goes through $w$, so
$w\in\kappa(S\setminus D)$. So $C_r=S$, and $|S|=\sum_{i<k}\sum_{j\le r}\binom{i+j}i=\binom{r+k+1}k-1$. If $g_T$
also determines $\kappa(T)$, every set $C$ with the property in Proposition~\ref{prop:delete}~(b) contains $C_r$, since
$\kappa(S\setminus D)=\kappa(C\setminus D)\subseteq C$ for $|D|\le r$. This example is
one rule. It does not show that every learner of a given class needs so many examples.

\paragraph{Thresholds need $r+1$ stored examples.}
For $d=1$ the core has at most $r+1$ examples. No deterministic learner that fits the data can do with
fewer in the following model, in which a memory consists of examples of the sample and
boundedly many further bits. Let $\Hc$ consist of the functions
$x\mapsto{\bf1}\{x\ge t\}$ on $\N$ with $t\in\N\cup\{\infty\}$. Let $A$ be a deterministic
learner, proper or not, that fits every realizable sample. For each realizable $S$ let a
memory be given that consists of at most $c$ examples of $S$ and an element of a fixed
finite set $\mathcal B$. Suppose that for every $D\subseteq S$ with $|D|\le r$ the
predictor $A(S\setminus D)$ is a function of the memory and of $D$. Then $c\ge r+1$. Lean has
this statement, too (Table~\ref{tab:claimsapp}).

\emph{A set on which the learner is regular.} Take $p,q\ge0$ with $p+q\le2r+2$, an
increasing sequence of $p+q+1$ numbers and an index $\ell\le p+q+1$. Remove the $\ell$-th
number $x$, label the first $p$ of the others zero and the last $q$ one, and let $v$ be
the prediction at $x$ that $A$ makes from this sample. Color each set of $2r+3$ numbers by
the table of the values $v$ that arise in this way from its first $p+q+1$ elements, for all
$p,q,\ell$. By Ramsey's theorem the color is constant on the sets of $2r+3$ elements of
some infinite $G_0\subseteq\N$. Every shorter sequence in $G_0$ extends by larger elements
of $G_0$. So there are numbers $v(p,q,\ell)$ with the following property. If
$T$ is a sample on $G_0$ with $p$ negative locations followed by $q$ positive ones,
$p+q\le2r+2$, then
\begin{equation}\label{eq:regular}
 A(T)(x)=v(p,q,\ell)
\end{equation}
for every $x\in G_0$ that is not a location of $T$ and has exactly $\ell-1$ locations of
$T$ below it. Let $G$ consist of every second element of $G_0$, starting with the second.
Then $G_0\setminus G$ has an element below $G$ and one between any two elements of $G$.

\emph{The samples.} Put $\chi(p,q)=v(p,q,p+1)$. This is the prediction between the last
negative and the first positive location. Start with $(p,q)=(r+1,r+1)$ and make $r+1$
moves. From $(p,q)$ move to $(p-1,q)$ if $\chi(p,q)=1$, and to $(p,q-1)$ otherwise. Before
each move $p+q\ge r+2$ and $p,q\le r+1$, so $p,q\ge1$. Let $\alpha$ be the number of moves
of the first kind and $\beta=r+1-\alpha$. Let $R^-$ consist of the $r+1-\alpha$ smallest
elements of $G$, let $I$ consist of the next $M$ elements, and let $R^+$ consist of the
$r+1-\beta$ elements of $G$ after $I$. For $E\subseteq I$ with $|E|=r+1$ let the sample
$S_E$ label $R^-$ and the $\alpha$ smallest elements of $E$ zero, and the other elements
of $E$ and $R^+$ one. It is realizable and has $r+1$ negative and $r+1$ positive
locations.

\emph{The memory of $S_E$ determines $E$.} We find the elements of $E$ one after the other.
Suppose that $i\le r$ of them were found in the first $i$ steps, and let $T$ be $S_E$
without them. We know the memory of $S_E$ and the deleted examples, hence $A(T)$. The
numbers $p$ and $q$ of negative and positive locations of $T$ are those after $i$ moves.
Suppose that $\chi(p,q)=1$, and let $x$ be the largest negative location of $T$. It belongs
to $E$, since the negative locations were removed in decreasing order and fewer than
$\alpha$ of them so far. Read $A(T)$ along $G_0$ upwards, from the first element above $R^-$
or from the first element of $G_0$ if $R^-$ is empty. At the locations of $T$ it shows their
labels. At all other elements of $G_0$, also at the deleted ones, it shows the numbers
\eqref{eq:regular}, which stay the same between two neighboring locations of $T$, where there
always is an element of $G_0\setminus G$. So the sequence of the maximal constant blocks
up to $x$ depends only on $p$, $q$, $|R^-|$ and the numbers $v$. The value at $x$ is
zero, and after $x$ it is $\chi(p,q)=1$. So $x$ is the last element of a block whose
number in this sequence is known. This determines $x$. If $\chi(p,q)=0$, the smallest
positive location of $T$ belongs to $E$ and is the first element of a block with a known
number. In both cases delete the element found and continue. After $r+1$ steps all of
$E$ is known, and only samples $S_E\setminus D$ with $|D|\le r$ were used.

\emph{Counting.} There are $\binom M{r+1}$ sets $E$, and the locations of all samples $S_E$ lie in one set of
$M+r+1$ numbers. So there are at most $|\mathcal B|(2(M+r+1)+1)^c$ memories. For large
$M$ this forces $c\ge r+1$. \qed

The model matters. On a finite domain \citet[Theorem~22]{ghazi} serve any number of
deletions for thresholds with $O(\log|X|\log n)$ bits, which are counters and not examples. They
call the compressions in their schemes related to stable ones, but incomparable (Section~3.2).
\citet[Proposition~4.4]{radic} bound from below the information about the sample that must be
stored for the threshold learner that returns the leftmost positive example, also for
approximate unlearning.

\paragraph{Constant error.}
Our learner fits all remaining data. If a model of error $\zeta$ is enough, one can store $m+r$ examples,
where $m$ depends only on $d$, $\zeta$ and the confidence $1-\delta$. For fixed $\zeta$ and $\delta$ one can take $m=O(d)$, while our bound on the core is triply exponential in $d$. For given numbers the comparison depends on $m+r$, also for $d=2$, since $m$ grows if $\zeta$ or $\delta$ gets small. For $d=1$ the core has only $r+1$ examples. Give the examples independent random priorities from a continuous distribution, so that they are distinct with probability one. Train a learner on the $m$ examples of
least priority and store the $m+r$ examples of least priority. After any $r$ deletions the $m$
remaining examples of least priority are among the stored ones, so the retrained model is computed
exactly. Let the data be at least $m+r$ i.i.d.\ realizable examples, and let the priorities and the
deleted positions together be independent of the data. The deleted positions may depend on the
priorities. The positions of the $m$ examples are a function of both, so these examples are i.i.d.\ as
well. If the learner has error at most $\zeta$ with probability at least $1-\delta$ on $m$ i.i.d.\
examples, so has the retrained model. The learner of \citet{hanneke} has this property for some
$m=O((d+\log(1/\delta))/\zeta)$. This model need not fit the remaining data.

\paragraph{Other work.}
\citet{lu} store a subset of the sample and retrain on what is left of it after deletions. This is exact under their
system-aware definition of unlearning. It need not equal retraining on all remaining data, since new examples may have to enter. The core
contains all that can enter within $r$ deletions. Maximum margin separators on separable data are an LP-type
problem, for which the count and the search of Proposition~\ref{prop:delete} are classical
\citep{clarksonshor,matousek}. The argument uses only stability, which the
Main Theorem provides for every VC class.

If predictions must lie in the class, point functions on a finite domain $X$, where $d=1$, cost
$\Omega(|X|)$ bits already for one deletion if examples may repeat and the sample size is at least of order $|X|$
\citep[Theorem~23]{ghazi}. Another task is to decide whether the remaining data are
realizable. For some classes of constant VC dimension this takes $\Omega(n)$ bits
after a constant number of deletions \citep[Theorem~3.5]{cherap}. For this task, too, a storage of at most
$C\log n$ bits for all $n$ implies finite VC dimension (their Corollary~3.4), and they extend this to $Cn^\alpha$ bits with a
constant $\alpha<1$. Their upper bound
(Theorem~5.4) branches over small unrealizable sets as we do over retained sets.

\subsection{Predictions in the Class}

We prove that the size cannot be bounded in terms of $d$, not even at $d=1$. Let $\Hc$
consist of the indicators of the $n\ge2$ points of $X$, so that $d=1$. Let
$S_x$ label every point except $x$ by zero. Within $\Hc$ only the
indicator of $x$ fits $S_x$. If a scheme with predictions in $\Hc$
retains neither $y$ from $S_x$ nor $x$ from $S_y$, then by stability
its predictor on $S_x\cap S_y$ equals both indicators, a contradiction.
So for each of the $n(n-1)/2$ pairs one retained set contains the other
point, and some retained set has at least $(n-1)/2$ examples
(\citealp[p.~4]{hsproper}, see also \citealp[Remark~18]{bousquet}).

\subsection{A Transfer Principle}

Parts (a) to (c) of Theorem~\ref{thm:cons} follow from one argument. It uses only
that every binary class of VC dimension at most $d$ has a scheme as in the Main
Theorem of size $f(d)$. So every better bound for binary classes carries over. Let
$E$ be the set of labeled examples of the new problem, let $\mathcal G$ be a binary
class on a domain $Z$ with $\vc(\mathcal G)\le d$, and let $\Lambda$ be a set.
For each $e\in E$ and each finite $\Theta\subseteq\Lambda$ let
$e_\Theta\subseteq Z\times\{0,1\}$ be a finite set, and let
$S_\Theta=\bigcup_{e\in S}e_\Theta$ for finite $S\subseteq E$. We assume that
$S_\Theta$ is realizable by $\mathcal G$ for every $\Theta$ if $S$ is a sample
of the stated kind.

Let $(\kappa',g')$ be a rule that serves all samples realizable by $\mathcal G$
at budget $f(d)$. It exists by the Main Theorem. Fix a linear order on $E$. For
every element of $\kappa'(S_\Theta)$ take the first $e\in S$ whose set
$e_\Theta$ contains it. Let $A_\Theta(S)\subseteq S$ be the set of these
examples. It has at most $f(d)$ elements if $S$ is of the stated kind.

Let $S$ be of the stated kind and let $A_\Theta(S)\subseteq U\subseteq S$. Then
$\kappa'(S_\Theta)\subseteq U_\Theta\subseteq S_\Theta$. By \eqref{eq:rule} the
sets $U_\Theta$ and $S_\Theta$ have the same retained set and the same
predictor. The first example of $S$ that generates a given element of the
retained set belongs to $A_\Theta(S)$, hence to $U$, and it is also the first
one in $U$. So $A_\Theta(U)=A_\Theta(S)$.

Take an ultrafilter $\mathcal U$ on the finite subsets of $\Lambda$ that
contains $\{\Theta:\Theta_0\subseteq\Theta\}$ for every finite
$\Theta_0\subseteq\Lambda$. As in Section~\ref{sec:passage}, let $\kappa(S)$ be
the one subset $K$ of $S$ with $\{\Theta:A_\Theta(S)=K\}\in\mathcal U$, and let
$G_S(z)=1$ exactly if $\{\Theta:g'_{S_\Theta}(z)=1\}\in\mathcal U$. For $S$ of
the stated kind and $\kappa(S)\subseteq U\subseteq S$ we obtain
\[
 |\kappa(S)|\le f(d),\qquad \kappa(U)=\kappa(S),\qquad G_U=G_S .
\]
Moreover, if $(z,b)\in S_\Theta$ for all $\Theta$ that contain some finite
$\Theta_0$, then $G_S(z)=b$. The predictor of the new problem will be a function
of $G_S$. The decoder can compute it from $\kappa(S)$, since
$G_{\kappa(S)}=G_S$.

\subsection{Multiclass Learning, Regression and Robustness}

\emph{(a) Multiclass.} Let $Z=X\times Y$, $\Lambda=Y$ and
$\mathcal G=\{(x,y)\mapsto{\bf1}\{h(x)=y\}:h\in\mathcal C\}$, which has VC
dimension at most $d$ by definition. For $e=(x,y_x)$ let
$e_\Theta=\{((x,y),{\bf1}\{y=y_x\}):y\in\Theta\}$. If $h$ fits $S$, its function
in $\mathcal G$ fits $S_\Theta$. For $(x,y_x)\in S$ and $y\in Y$ all sets
$\Theta$ containing $y$ give $G_S(x,y)={\bf1}\{y=y_x\}$. At $x$ predict the label
$y$ with $G_S(x,y)=1$ if there is exactly one, and a fixed label otherwise. This
is correct on $S$.

\emph{(b) Regression.} Let $Z=X\times\mathbb R$, $\Lambda=\mathbb R$ and
$\mathcal G=\{(x,\theta)\mapsto{\bf1}\{h(x)\le\theta\}:h\in\mathcal C\}$. For
$e=(x,y_x)$ let
$e_\Theta=\{((x,\theta),{\bf1}\{y_x\le\theta\}):\theta\in\Theta\}$.
As before $G_S(x,\theta)={\bf1}\{y_x\le\theta\}$ for $(x,y_x)\in S$ and every
real $\theta$. At $x$ predict the infimum of $\{\theta:G_S(x,\theta)=1\}$ if this
is a real number, and $0$ otherwise. For $(x,y_x)\in S$ the infimum is $y_x$. If
all functions in $\mathcal C$ take values in $[0,1]$, clip the predictions to
$[0,1]$.

\emph{(c) Robust classification.} Let $Z=\Lambda=X$ and $\mathcal G=\Hc$. For
$e=(x,y)$ let $e_\Theta=\{(z,y):z\in\Gamma(x)\cap\Theta\}$. If $h$ is robustly
correct on $S$, it fits $S_\Theta$. For $(x,y)\in S$ and $z\in\Gamma(x)$ all
sets $\Theta$ containing $z$ give $G_S(z)=y$. So $G_S$ itself is robustly
correct on $S$. \qed

\subsection{Sequences and Credit Attribution}\label{app:credit}

\emph{Sequences.} For a sequence with repetitions, apply a rule to its set $S$ of examples
and keep the first occurrence of each retained one. If one deletes an entry that is not kept, the set
of the remaining examples still lies between $\kappa(S)$ and $S$, so the same entries are kept. This is
the form of \citet[Definition~14]{bousquet}. Their risk bound applies under a measurability condition, which
holds if $X$ is countable with all subsets measurable.

\emph{(d)} We first extend the binary scheme to samples that are not realizable. Let
$d\ge2$, and let $s$ be the test size at level $d+1$. Call a finite labeled
set \emph{locally realizable} if each of its subsets with at most $s$ elements
is realizable. On a finite domain apply the induction claim at level $d+1$ to
the single class $\Hc$ and the family of all locally realizable sets. For $m=1$
each set in this family satisfies condition (F), and (D) holds since
$\vc(\Hc)\le d$. So a rule serves this family at budget $f(d)$.

The passage to arbitrary classes in Section~\ref{sec:passage} preserves this. A
subset of $\bar S$ with at most $s$ elements lifts to a subset of $S$ of the
same size. A locally realizable set has finitely many subsets, so it is locally
realizable for some finite subclass and all larger ones. We obtain a rule
$(\kappa,g)$ for arbitrary $X$ and $\Hc$ that serves all locally realizable sets,
and in particular all realizable ones, at budget $f(d)$.

If $S$ is not locally realizable, redefine $\kappa(S)$ to be its first subset
with at most $s$ elements that is not realizable, in a fixed well-order of the
finite labeled sets, and let $g_S$ be zero. If
$\kappa(S)\subseteq U\subseteq S$, then $U$ is not locally realizable either, and
$\kappa(S)$ is still the first such subset of $U$. If $S$ is locally realizable, so
are its subsets. So \eqref{eq:rule} holds for every finite $S$. By
\eqref{eq:cost} we have $s=a_d+1\le L(a_d)\le c_d(a_d)\le f(d)$, and hence
$|\kappa(S)|\le f(d)$ for every $S$.

For a finite sequence let $S$ be the set of its examples. Output the predictor
$g_S$ and credit the examples in $\kappa(S)$. Delete an entry whose example is not
credited. The set $U$ of the remaining examples satisfies
$\kappa(S)\subseteq U\subseteq S$, so the output does not change.

For $d\le1$ take a rule that serves all realizable samples, and on sequences that
are not realizable output the zero function and credit all examples. The same works for every $d$ with any
scheme as in the Main Theorem, but then the bound on the credits holds for realizable sequences only. This proves (d)
and completes the proof of Theorem~\ref{thm:cons}. \qed

For $d\le1$ the rule of Appendix~\ref{sec:two} is better. It fits every sample
whose subsets with at most two elements are realizable. So one credited example
suffices on realizable sequences and two on every sequence.

If an example occurs several times and is credited, every occurrence counts as
credited in the condition on deletions, and the example counts once in the bound
$f(d)$. With the credited examples listed in a fixed order, the output is
exactly the pair that \citet[Definition~1]{livni} compare.

\emph{Learning.} Let $X$ be countable with all subsets measurable,
or let $\Hc$ be finite with
measurable members. In the second case the predictor at $x$ depends only on the
labels $(h(x))_{h\in\Hc}$ and is measurable. \citet{livni} call a law realizable
if a sample from it, of any finite size, is realizable with probability one. For such a law and
$n>2f(d)$ the error of the predictor after $n$ examples is at most
$2(f(d)\ln4+\ln(1/\delta))/(n-2f(d))$ with probability at least $1-\delta$
\citep[Theorem~15]{bousquet}. Their proof uses only this property of the law.

\subsection{Further Comparisons}\label{app:further}

\paragraph{Schemes without stability.}
Bounded schemes for the first three parts of Theorem~\ref{thm:cons} without stability
are known \citep{dmy,ahr} and much smaller. With the binary scheme of \citet{cai}
the reductions of \citet[Theorems~3.5 and~4.8]{ahr} give size
$O(d^2\log^2d)$, counting examples and bits, for (a) and (b). By the lower bound of \citet{wu} this is $O(f(d))$ for
every $f$ that bounds stable binary schemes. So the existence of exact regression schemes of size
$O(f(d))$ also follows from these works, but not their stability. \citet{ahr} also obtain schemes for approximate regression and for
perturbation sets of bounded size. Their schemes may send bits, too. If a scheme with bits is stable, so that $\kappa(S)$, bits included, does not change when discarded examples are
deleted, the bits are not needed. The decoder can compute them from the retained
examples. For (c) the proof of
Theorem~4 of \citet{mhs} gives $O(dd^*)$, where $d^*<2^{d+1}$ is the dual VC
dimension. We claim nothing about the rate of robust learning, for which optimal
bounds are known \citep{montasser,hsrobust}.

\paragraph{Other stable schemes.}
For every class of VC dimension $d$, a boosting method of \citet{dcl}
gives a \emph{randomized} stable scheme with $O(d\log n)$ examples for samples
of size $n$ and a small constant failure probability
\citep[Lemma~4.2]{livni}. A claimed
stable scheme of quadratic size for all finite classes \citep{mz} has been
withdrawn.
Sending the first available entry of a fixed list of labeled sets, as in \citet{zrl}, is stable, but
can need quadratically more examples than other stable schemes \citep{huanglusep}. An \emph{order compression scheme}
\citep{darnstaedt} fixes an order of a finite set of hypotheses that contains the class. It predicts with the first hypothesis that
fits the sample and retains a smallest subset for which this hypothesis is still the first one. It is stable if a fixed order decides
between such subsets. Size $d$ is possible for finite maximum, intersection-closed and Dudley classes and for finite classes of VC dimension one
\citep[Corollary~5]{darnstaedt}. The Pick-to-Learn
algorithm of \citet{ptl} adds examples to a training set one after the other until the learner
is right on all others. The resulting scheme is stable for every learner, but for some learners the
retained set grows with the sample.

\paragraph{Conditional mutual information.}
Fix a supersample of $n$ pairs of examples, and let $n$ fair bits choose one example of each pair. Let a stable scheme of
size $k$ serve every sample that can be chosen in this way. Then the mutual information between its output and the
bits is at most $2k\ln2$ nats, also if the output contains the retained set. The conditional mutual information (CMI, \citealp{sz}) is the
average of this quantity over supersamples of independent examples from a law. So the same bound holds for the CMI \citep[Theorem~3.4]{hagunified}
if the scheme serves the samples from the law with probability one and this average is defined. The average needs a measurability
condition, which holds on a countable domain with all subsets measurable. On such a domain every
class of VC dimension $d$ has a consistent learner whose CMI is at most
$2f(d)\ln2$ nats for every realizable law and every $n$. \citet{szopen} conjecture $O(d)$ for proper learners, but
if they are consistent no function of $d$ suffices \citep{hagproper}. For improper
ones $O(d)$ is open, and \citet{hw} prove it for the weaker evaluated CMI.

\section{Data That Are Not Realizable}\label{app:menu}

This appendix gives one stable rule for all finite labeled sets. Its size grows with the
least number of errors of a hypothesis. For $s\ge1$ call a finite labeled set
\emph{$s$-locally realizable} if each of its subsets with at most $s$ elements is
realizable. Such a set gives no location two labels if $s\ge2$, and its subsets are
$s$-locally realizable, too. In dimension two we need the following form of
Theorem~\ref{thm:two}.

\begin{lemma}[Local realizability suffices]\label{lem:local}
Let $X$ and $\Hc$ be finite and $\vc(\Hc)\le2$. Some rule serves all $15$-locally
realizable sets at budget $62$.
\end{lemma}
\begin{proof}
Run the rule of Appendix~\ref{sec:two} with the family $\Fc$ of all $15$-locally realizable
sets in place of all realizable samples. This family is downward closed, and so is what
remains of it at each step. Its members with at most $15$ elements are realizable. The
proof of Theorem~\ref{thm:two} uses realizability in four places.

(1) If $x$ is ambiguous for the key $K$, both sets $K\cup\{(x,u)\}$ have hypotheses that
fit them. They have at most $14$ elements, so this holds here as well. It gives $|K|=13$
and, in Lemma~\ref{lem:replace}, that $V(K\cup U)$ is a proper subset of $V(K)$. So the references exist as before.

(2) Lemma~\ref{lem:replace} compares $|V(K)|$ with $|V(K')|$, where $K'\in\Fc$ consists of
$U$ and the elements of $K$ outside $D$. Since $|K'|\le13$, the choice of $K$ as a
minimizer applies.

(3) In Lemma~\ref{lem:scores} the patterns $01$ and $11$ on a pair of points occur in
$V(K)$. This holds since $K$ together with the two labeled points belongs to $\Fc$ and has
$15$ elements. Part (ii) of that proof uses only $\vc(\Hc)\le2$.

(4) In the proof of Lemma~\ref{lem:fewest} some hypothesis fits $e$, $e_{j+1}$ and $(x,w)$. These are at most three
elements of $S_w\in\Fc$. No member of $\Fc$ gives a location two labels.

Lemma~\ref{lem:keys}, the certified choice, the cells, Lemma~\ref{lem:test} and the argument
that the first key stays first do not refer to realizability.
\end{proof}

\begin{theorem}[All finite samples]\label{thm:all}
Let $\Hc$ be nonempty and $\vc(\Hc)\le d$. For a finite labeled set $S$ let $e(S)$ be the
least number of elements of $S$ that a hypothesis in $\Hc$ labels wrongly. There is a rule
$(\kappa,g)$ such that \eqref{eq:rule} holds at every finite labeled set $S$, such that
$g_S$ fits $S$ if $S$ gives no location two labels, and such that
\[
 |\kappa(S)|\le(1+e(S))f(d)\ \text{ if }d\ge2,\qquad
 |\kappa(S)|\le1+2e(S)\ \text{ if }d\le1 .
\]
For $d=2$ there also is such a rule with $|\kappa(S)|\le62+15e(S)$.
\end{theorem}
\begin{proof}
In each case there are a number $s$ and a rule $(\kappa_0,g^0)$ that serves all $s$-locally
realizable sets, which we call \emph{good}, at some budget $k$.

\emph{Case $d\ge2$.} Here $s=a_d+1\le f(d)$ and $k=f(d)$. This is the extended binary
scheme in the proof of Theorem~\ref{thm:cons}~(d).

\emph{Case $d\le1$.} Here $s=2$ and $k=1$, with the rule of Appendix~\ref{sec:two} for
dimension one. To see this, let the subsets of $S$ with at most two elements be realizable.
Then the sets $D_x$ with $x\in P$ meet pairwise, and so they form a chain. The rule is right
on $P$. If $P$ is empty, it predicts $h_0$, which is right. Otherwise let $x$ be a location
of $S$ outside $P$. Some hypothesis differs from $h_0$ at $x^*$ and agrees with it at $x$.
So $D_{x^*}\not\subseteq D_x$, and the prediction $h_0(x)$ is right. Stability holds as
there.

\emph{Case $d=2$, second rule.} Here $s=15$ and $k=62$. For finite $X$ and $\Hc$ this is
Lemma~\ref{lem:local}. The passage to arbitrary domains and classes is the one in the proof
of Theorem~\ref{thm:cons}~(d). A set of at most $15$ elements of the image $\bar S$ lifts to
a subset of $S$ of the same size, and a good set is good for some finite subclass and all
larger ones.

\emph{The rule.} Fix a well-order on the finite labeled sets. Given $S$, put $S_0=S$. While
$S_i$ is not good, let $W_{i+1}$ be the first subset of $S_i$ with at most $s$ elements that is not
realizable, and put $S_{i+1}=S_i\setminus W_{i+1}$. Let $S_j$ be the first good set. Retain
\[
 \kappa(S)=W_1\cup\dots\cup W_j\cup\kappa_0(S_j) .
\]
If $x$ is a location of one of the sets $W_i$, take the first such $W_i$ and let $g_S(x)=1$
exactly if $(x,1)\in W_i$. At all other $x$ let $g_S(x)=g^0_{S_j}(x)$.

\emph{Fit.} Let $S$ give no location two labels. Then no location of a $W_i$ occurs in
$S_j$. So $g_S$ fits $S$.

\emph{Size.} Let $h\in\Hc$ label $e(S)$ elements of $S$ wrongly. Each $W_i$ is not
realizable, so it contains one of them. The sets $W_i$ are disjoint, so $j\le e(S)$ and
$|\kappa(S)|\le s\,e(S)+k$. This is at most the stated bound in each case.

\emph{Stability.} Let $\kappa(S)\subseteq U\subseteq S$ and
$U_i=U\setminus(W_1\cup\dots\cup W_i)$. We show by induction that the first $j$ sets
removed from $U$ are $W_1,\dots,W_j$. Let this hold for the first $i<j$ sets. Then
$W_{i+1}\subseteq U_i\subseteq S_i$, since $W_{i+1}\subseteq\kappa(S)\subseteq U$ and $W_{i+1}$ is
disjoint from $W_1,\dots,W_i$. So $U_i$ is not good. Its subsets with at most $s$ elements
that are not realizable are among those of $S_i$, and $W_{i+1}$ is the first of them. So
$W_{i+1}$ is removed next. After $j$ steps
$\kappa_0(S_j)\subseteq U_j\subseteq S_j$. So $U_j$ is good, the removal stops, and
\eqref{eq:rule} for the base rule gives $\kappa_0(U_j)=\kappa_0(S_j)$ and
$g^0_{U_j}=g^0_{S_j}$. Hence $\kappa(U)=\kappa(S)$. Also $g_U=g_S$, since both are defined
from the same sets $W_1,\dots,W_j$ and the same base predictor.
\end{proof}

Since $e(T)\le e(S)$ for $T\subseteq S$, Proposition~\ref{prop:delete} applies to every
finite labeled set $S$, with $k=(1+e(S))f(d)$ if $d\ge2$, and with $k=62+15e(S)$ for the second
rule if $d=2$. The size of the core then grows with $e(S)$.

Some growth with $e(S)$ is unavoidable. Suppose that an infinite domain is given, that
$\Hc$ contains the zero function, and that a scheme without side information retains at most
$c$ examples of every $S$ with $e(S)\le e$ and one label per location, and fits these sets.
On $n\ge e\ge1$ points there are at least $(n/e)^e$ labelings with at most $e$ ones, and the retained set determines the
labeling. So $(n/e)^e\le(2n+1)^c$ for every $n\ge e$, and hence $c\ge e$. The scheme need not be
stable for this.

An \emph{agnostic} compression scheme need only make at most as many errors on $S$ as the best
hypothesis. Without stability its size need not grow with $e(S)$. One applies a scheme for realizable
samples to the examples that a best hypothesis labels correctly \citep{dmy}. This choice need not be
stable under deletions, and the predictor need not fit $S$.

\section{A Lower Bound on Grids}\label{app:lower}

\paragraph{Only the predictor fixed.}
This appendix concerns the weaker notion
of \citet[Definition~8]{hk} in the set form of \citet[Eq.~(1)]{wu}, in which
only the predictor is fixed. Here a rule is a map $g$ that
assigns a predictor to every sample. It serves a family $\Fc$ at budget $k$ if at
each $S\in\Fc$ it fits $S$ and has a \emph{support} $K$, that is,
\begin{equation}\label{eq:support}
 K\subseteq S,\quad |K|\le k,\qquad
 K\subseteq U\subseteq S\ \Longrightarrow\ g_U=g_S\text{ on }X .
\end{equation}
If $(\kappa,g)$ serves $\Fc$ in the sense of \eqref{eq:rule}, then
$\kappa(S)$ is a support of $g$ at $S$. So lower bounds for this notion hold for the
notion of the Main Theorem, too.

\paragraph{The result.}
For integers $M\ge1$ and $N\ge0$ let $[N]=\{0,\ldots,N-1\}$. The threshold grid class
on $[N]^M$ consists of $x\mapsto {\bf1}\{x_j\ge t\}$, with $j\in[M]$
and $0\le t\le N$. Write $R(M)$ for the least support budget that works
for all $N$, allowing the rule to depend on $N$. It is finite by the Main Theorem, since
the VC dimension of the class is bounded in terms of $M$.

\begin{theorem}[Grid lower bound]\label{thm:grid}
For every integer $M\ge1$,
\[
 M\le (2R(M)+1)\left\lceil R(M)/2\right\rceil .
\]
\end{theorem}

\citet[Theorem 12]{yg} prove the stronger inequality $M\le 2k\lceil k/2\rceil+1$ for a uniform budget
$k\ge1$. The two agree for $k\le2$. They also have schemes of size $O(M^{5/7})$ for these grids, which answers another question of Wu. We include our derivation because
\eqref{eq:gap} and \eqref{eq:grow} rest on it and because it is formally verified.
We adapt the overlap and translation argument of \citet{wu}. See also the two-label
construction of \citet[Theorem~12]{yg}. An exceptional
coordinate in our construction reverses the side of a row. This lets the
two final queries share the cost of specifying the coordinates that
cannot be moved.

Suppose a rule of budget $k$ exists. Fix $r\ge0$ with $k\le2r$ and
suppose toward a contradiction that $M>2kr+r$. In this section write
\[
 H=(M+1)^k+1,\qquad T=kM(3H+1)+1,\qquad L=MT+4H+10.
\]
Call a sample \emph{separated} if on some coordinate all its negative entries
are strictly below all its positive entries. On $[N]^M$ this means realizable
by the grid class. We use the finite comparison reduction
of~\citet[Lemma~4]{wu}. For every side length $n$ there is a finite Ramsey
cutoff with the following property. If $N$ is at least this cutoff, a rule
of budget $k$ for $[N]^M$ gives a rule on $[n]^M$ that fits every separated
sample, has a support of size at most $k$ there, and is invariant under all
maps that preserve the within-coordinate comparisons, including ties, of
sample and query together. We take $n=4L+1$ and read the resulting rule $g$
on integer points. We need its fitting and stability guarantees only for separated samples
whose entries are in $[1,L]\cup[3L,4L-1]$. These entries and any
one query can be embedded in $4L+1$ slots per coordinate preserving
comparisons. One can reserve a slot between the two intervals and one
at each exterior end. This is the setting of the local transfer in
Wu's reduction.

\paragraph{Signed rows.}
A row consists of a positive integer vector $u$ with $\sum_j u_j\le L$,
a label $b\in\{0,1\}$ and a flip set $E\subseteq[M]$ of size at most $r$.
Its entry at $j$ is $u_j$ when $b\oplus{\bf1}\{j\in E\}=0$,
and $4L-u_j$ otherwise. Let $S_i$ consist of all rows with $i\notin E$.
Coordinate $i$ separates $S_i$. We identify a row family with its
labeled image when applying the rule.

\begin{lemma}[Overlap]\label{lem:overlap}
Some $S_i$ has a support $K$ of at most $k$ rows such that $g(K)$
fits every signed row.
\end{lemma}
\begin{proof}
Lift each support to rows $K_i$ in $S_i$, choosing one preimage per
observation. Let $E_i$ be the union of their flip sets, so $|E_i|\le kr$.
By double counting choose $i$ with $|\{j:i\in E_j\}|\le kr$. For any
signed row with flip set $E$ choose
\[
 j\notin E_i\cup\{j':i\in E_{j'}\}\cup E .
\]
The row belongs to $S_j$ and $K_i\cup K_j$ lies in both $S_i$ and $S_j$.
Stability through this union gives $g(K_i)=g(S_j)$. Hence $K_i$ works
simultaneously for all rows.
\end{proof}

\paragraph{Moving a query.}
Take $K$ as in Lemma~\ref{lem:overlap}. Some integer $1\le t\le T$
has no retained level $u_j$ in $[t,t+3H]$, since each of at most $kM$
levels forbids at most $3H+1$ choices. Call a level high if $u_j\ge t$.
For all but a set $B$ of at most $k$ coordinates, each $j\notin B$
admits an integer vector $v$ with
\[
 v_j>0,\qquad |v_{j'}|\le H,\qquad
 \sum_{j':\,u_{j'}\ge t} v_{j'}=0\quad\text{for every row of }K.
\]
Indeed let $B$ be the coordinates admitting no such vector. Assign
values in $\{0,\ldots,H-1\}$ to $B$ and zero elsewhere. The list of
high-level sums determines this assignment, since otherwise a difference
in one of the two directions gives a forbidden motion. Thus
$H^{|B|}\le ((M+1)H)^k<H^{k+1}$, as in~\citet{wu}.

For a chosen $j\notin B$, let $K^\pm$ add $\pm v_{j'}$ to the high
levels in coordinate $j'$ of each row of $K$, preserving labels and
flip sets. The gap ensures positivity and the sums are unchanged. Both
enlargements $K\cup K^\pm$ remain inside $S_i$, so each gives $g(K)$.

Pin all query coordinates other than $j$ at either $t$ or $4L-t$.
At $j$ use either $p$ or $4L-p$ with $t\le p\le L$. Replacing $p$ by
$p+v_j$ preserves the answer. To see this, send $K^-$ to $K$ and $K$
to $K^+$ by advancing the high levels by $v_{j'}$. This gives an order
preserving map from the negative enlargement to the positive one, with
the stated change in query. In each of the two outer intervals, the low
levels stay put and the high levels all translate by the same amount
in level coordinates. In the source enlargement high levels exceed
$t+2H$. Hence the pinned entries keep all comparisons. At $j$ the
query translates along with the high levels and stays above the low
levels in level coordinates. The two sides remain separated since
$L+H<2L$. Invariance and stability now imply the assertion.

Starting at $p=t$, iterate until $L<p<2L$. The two possible entries
$p$ and $4L-p$ are now in the open middle interval, where their comparisons
with $K$ coincide. Consequently switching $t$ and $4L-t$ at $j$ does
not change the prediction. On the cube $\{t,4L-t\}^M$ the rule $g(K)$
therefore depends only on $B$.

\paragraph{Collision.}
Partition $B=D\cup E$ into disjoint parts of size at most $r$. Take a
negative row flipping $D$ and a positive row flipping $E$, both with
every level $t$. They are valid since $Mt\le L$. Their entries on $B$
coincide, so $g(K)$ gives them the same prediction, contradicting
Lemma~\ref{lem:overlap}. Taking $r=\lceil k/2\rceil$ yields
$M\le (2k+1)\lceil k/2\rceil$ for sufficiently large $N$. Applying this
to the uniform budget finishes Theorem~\ref{thm:grid}.

\paragraph{The lower bound for $f$.}
For \eqref{eq:gap} consider the functions $x\mapsto{\bf1}\{x_j\ge t\}$ on
$[N]^M$ with $M=\binom d{\lfloor d/2\rfloor}$ and
$d\ge1$. The VC dimension of this class is at most $d$ by a
middle-layer argument. \citet{gey} computed the dimension on $\mathbb R^M$, and \citet{wu} has the form for
grids. On a shattered set a coordinate can
realize at most one subset of any given size, since its threshold traces
are nested. The middle layer on $d+1$ points has more than $M$ subsets. So every $f$ that
bounds stable compression for all finite classes of VC dimension at most $d$ satisfies
$R(M)\le f(d)$, and Theorem~\ref{thm:grid} gives
\eqref{eq:gap}. By Theorem~12 of \citet{yg} the right-hand side can be replaced by
$2f(d)\lceil f(d)/2\rceil+1$, which is smaller if $f(d)\ge3$. An upper bound of \citet{hsstable} that depends also on the
VC dimension of the dual class is $2^{O(d^2\log(2d))}$ if this dimension is $O(d)$.

\paragraph{The cost of the induction must grow with the number of classes.}
If the Induction Claim of Section~\ref{sec:model} holds at level two with some $s$, $q$
and $c$, then for every $M\ge1$
\begin{equation}\label{eq:grow}
 \max_{1\le m\le M}c(m)\ \ge\ \tfrac14\big(\sqrt{16M+1}-3\big)-8192\,s\ln M .
\end{equation}
To see this, take a grid $[N]^M$ of any side length. Let $V_i$ consist of the thresholds on
coordinate $i$. The positive
sets of these thresholds form a chain, so no $V_i$ shatters two points.

On a realizable sample $S$ start with $T^*=\varnothing$. A coordinate
survives if some member of $V_i$ fits $T^*$. While some test $T\subseteq S$ of size
at most $s$ would remove more than an $\varepsilon$ fraction of the survivors,
add the first such $T$ in a fixed order to $T^*$. A coordinate that realizes $S$
is never removed. So after $t$ additions at least one and at most
$M(1-\varepsilon)^t$ coordinates survive, and hence $t\le8192\ln M$. As in
Section~\ref{sec:general}, the set $T^*$ certifies itself. For the samples with the
same $T^*$ use the list of the $m\le M$ surviving classes, each restricted to
its members that fit $T^*$. Condition (F) holds because the procedure has
stopped, and (D) holds because no class shatters two points. So a rule serves
these samples at budget $c(m)$. By the grouping argument the grid class has a
stable scheme of size at most $8192\,s\ln M+\max_{1\le m\le M}c(m)$ for every side length. So
$R(M)$ is at most this number. Theorem~\ref{thm:grid} gives
$2M\le(2R(M)+1)(R(M)+1)$, that is, $R(M)\ge\frac14(\sqrt{16M+1}-3)$. This proves
\eqref{eq:grow}. By Theorem~12 of \citet{yg} the first term on its right can be replaced by
$\frac12(\sqrt{4M-3}-1)$, which is larger if $M\ge4$.

Fix $s$ and $c$. By \eqref{eq:grow} the maximum of $c(m)$ over $1\le m\le M$ is at least
$(1-o(1))\sqrt M$. It is attained at some $m\le M$, and this $m$ tends to infinity
with $M$. So $c(m)\ge(1-o(1))\sqrt m$ for infinitely many $m$. All of this holds for every tolerance
$\varepsilon=1/T$ with an integer $T\ge2$, if $T$ replaces $8192$ in \eqref{eq:grow}.

\paragraph{The three exponentials in $f$.}
Let $a_\ell$ be the parameter $a$ of Table~\ref{tab:param} in the step from level $\ell$ to level
$\ell+1$. The next step has $s=a_\ell+1$ and $q=a_\ell$. With $N=\Theta(\log(2s))$ this gives
$a_{\ell+1}=2^{23}qsN=\Theta(a_\ell^2\log a_\ell)$, and hence $\log a_\ell=\Theta(2^\ell)$. From one parent
at level $d+1$ the recurrence \eqref{eq:cost} budgets for up to $a_d\cdots a_2$ classes at level two. The
certificate size $L$ is exponential in this number, and all costs are nondecreasing in $m$. So
$\log_2f(d)=(2+o(1))a_2\cdots a_d$. This gives $\log_2\log_2f(d)=\Theta(2^d)$. The explicit form is
$12\cdot2^d\le\log_2\log_2f(d)\le92\cdot2^d$ for $d\ge2$.

If all certificates have a size between $1$ and
$B$ that does not depend on $m$, the recurrence gives for $d\ge1$ a bound between $2^{6\cdot2^d}$ and
$B\,2^{46\cdot2^d}$.

\section{Running Time for a Fixed Dimension}\label{app:time}

This appendix proves the statement on the running time in Section~\ref{sec:limits}. The Running Time
Theorem is not formalized. Lean has both rules of this appendix on every domain, the one for every fixed
dimension and the one of size $62$ for dimension two, and proves their size, their fit and their
stability. It also bounds cost functions that are written next to these rules, but no theorem in Lean says
that a machine runs the rules at this cost. The end of this appendix gives the details. Lean also has the
Decoder Lemma, the key without a list, and Section~\ref{sec:compute} except for the times to solve
the quadratic program and the linear feasibility problems and for the length of $\pi$. Here $\Hc$ is finite and given as a list of $N\ge1$ functions, and $X$, which
may be infinite, has a fixed linear order. The rules below are defined on realizable samples
only. This suffices, since all subsets of a realizable sample are realizable.

\begin{timethm}
There are an absolute constant $c$ and constants $C_d$ with the following property. Let
$\Hc$ have $N\ge1$ members and $\vc(\Hc)\le d$. We count time in bit operations. There is a scheme as in the Main Theorem of size
$f(d)$ such that $\kappa(S)$ can be computed in time $C_d(|S|+1)^{C_d}N^c$ from $S$, the labels of
the hypotheses on $S$ and the order of the locations of $S$, and $\rho(K)(x)$ in time $C_dN^c$ from $K$, the labels of the hypotheses on $K$
and $x$ and the order of these locations.
For $d=2$ there is one of size $62$ whose encoder goes through all subsets of $S$ with at most $13$ elements and runs in time
polynomial in $n=|S|$ and $N$, and whose predictions take time polynomial in $N$.
\end{timethm}

On a domain with $M$ points $N$ is at most $(M+1)^d$. The constants are far too large for
use. Already in the first step of the induction a test has up to $225{,}898$ elements, so up to
this sample size the encoder goes through all subsets of $S$. For $d=2$ the decoder goes through all sets of at most $13$ among up to $63$ examples. These are about
$1.4\cdot10^{13}$ sets. For finite classes
\citet[Theorem~1]{zrl} have stable schemes whose size is at most $\mathrm{Ldim}\le\log N$, and also
$O(d\log^2(2+\mathrm{Ldim}/d))$ for $d\ge2$. This is smaller than $f(d)$ unless $N$ is astronomically large, and
smaller than $62$ if $N<2^{62}$.

\subsection{Computing the Certified Equilibrium}\label{sec:compute}

\paragraph{An explicit $\lambda$.}
Lemmas~\ref{lem:compare} and~\ref{lem:test} use $\beta$ only through the facts that it is
positive, at most one and at most each of the values of the form that it bounds. In our rules all scores are
integers between $0$ and $N$. If $t_i(Z)>t_i(T)$ for at least $\nu+1$ indices $i$, then
\[
 B(\phi(Z),\phi(T))\ \ge\ \beta_0:=\frac1{2\Delta(\nu+2)^{2(\nu+1)N+1}} .
\]
Indeed, before the division by the two normalizing sums, the proof of Lemma~\ref{lem:skew} shows that the first sum
is at least $(\nu+2)/(\nu+1)$ times the second. So the difference is at least $1/(\nu+2)$
times the first sum, which has $\Delta/2$ terms, each at least one. Each normalizing sum is at
most $\Delta(\nu+2)^{(\nu+1)N}$. Also $\beta_0<1$. So $\lambda=\beta_0/2$ works for all domains at once, and
finiteness of $X$ is no longer needed for the choice of $\lambda$. Lemma~\ref{lem:mix} and its proof
remain valid for an infinite set $\Omega$ if the sets $\mathcal T$ are finite, since only a first
candidate inside $\mathcal T$ is needed. Sections~\ref{sec:selection} and~\ref{sec:general} use a finite
domain only for these two purposes.

\paragraph{The point $\pi$.}
Let $\phi$, $B$ and $\lambda$ be rational. For $\alpha\in\mathbb R^{\mathcal T}$ write
$p_\alpha=\sum_{T\in\mathcal T}\alpha_T\phi(T)$. Minimize $\lambda|p_\alpha|^2-\eta$ over all $\alpha$ and
$\eta\in\mathbb R$ with $\alpha\ge0$, $\sum_T\alpha_T=1$ and
\[
 B(\phi(T),p_\alpha)+\lambda\langle\phi(T),p_\alpha\rangle\ge\eta\qquad(T\in\mathcal T).
\]
Since $B$ is skew, the average of the left sides with the weights $\alpha_T$ is
$\lambda|p_\alpha|^2$. So the minimized quantity is never negative. It is zero if $p_\alpha=\pi$ and
$\eta=\lambda|\pi|^2$. Conversely, if it is zero, then $p_\alpha$ satisfies \eqref{eq:eq}, so
$p_\alpha=\pi$ by uniqueness. This is a convex quadratic program with rational data. An exact
rational solution can be found in polynomial time \citep{kozlov}. It gives $\pi$, and this
point is rational.

\paragraph{The certificate.}
Fix an order of $\Omega$ and use the following order of its finite subsets in the proof of
Lemma~\ref{lem:mix}. A set precedes another one if the smallest element that lies in exactly
one of them lies in the other one. Then the first subset $\mathcal A$ of $\mathcal T$ with
$\pi(\mathcal T)$ in the convex hull of $\phi(\mathcal A)$ is found by greedy deletion. Go
through $\mathcal T$ in the fixed order and remove $T$ whenever $\pi(\mathcal T)$ stays in the
convex hull of the images of the remaining elements. Indeed, among the sets that agree with
the earlier decisions those without $T$ come first. No proper subset of the result has
$\pi(\mathcal T)$ in the convex hull of its image. So the images of its elements are affinely
independent, the result is in the list in the proof of Lemma~\ref{lem:mix}, and for Lemma~\ref{lem:test} it has at most $\Delta-1$
elements by the proof of Lemma~\ref{lem:test}. The certificate is therefore the one in the proof of
Lemma~\ref{lem:mix} for this order, and it costs at most $|\mathcal T|$ linear feasibility
problems with rational data. This is the deletion filter for infeasible linear systems
\citep{chinneck}. The length of $\pi$ is polynomial in the length of the quadratic program, because
$\pi$ is computed from it in polynomial time. Each feasibility problem is a convex quadratic program without a
quadratic term, so it can be solved in polynomial time, too \citep{kozlov}.

\subsection{The Encoder Determines a Decoder}

\begin{declemma}
Let $\Fc$ be a downward closed family of finite labeled sets. Let $\kappa:\Fc\to\Fc$ satisfy $\kappa(S)\subseteq S$ and
$\kappa(U)=\kappa(S)$ whenever $\kappa(S)\subseteq U\subseteq S$. There is a decoder $\rho$ such
that $\rho(\kappa(S))$ fits $S$ for all $S\in\Fc$ if and only if
\begin{equation}\label{eq:decodable}
\text{there are no $K$ and $x$ with }K\cup\{(x,u)\}\in\Fc\text{ and }
\kappa(K\cup\{(x,u)\})=K\text{ for both }u\in\{0,1\}.
\end{equation}
In this case one may let $\rho(K)(x)=1$ exactly if $K\cup\{(x,1)\}$ belongs to $\Fc$ and
$\kappa$ maps it to $K$.
\end{declemma}
\begin{proof}
If there are such $K$ and $x$, then $\rho(K)$ would have to fit both sets, which is
impossible. Conversely assume \eqref{eq:decodable} and define $\rho$ as stated. Let $S\in\Fc$,
$K=\kappa(S)$, $(x,y)\in S$ and $U=K\cup\{(x,y)\}$. Then $K\subseteq U\subseteq S$, so
$U\in\Fc$ and $\kappa(U)=K$. If $y=1$, then $\rho(K)(x)=1$. If $y=0$, then by
\eqref{eq:decodable} the set $K\cup\{(x,1)\}$ is not in $\Fc$ or is not mapped to $K$. So
$\rho(K)(x)=0$.
\end{proof}

If a set $S\in\Fc$ has both labels at $x$, no predictor fits $S$, and \eqref{eq:decodable} fails
for $x$ and $K=\kappa(S)$. So the lemma needs no hypothesis on the labels.

So a prediction costs one run of the encoder on at most $k+1$ examples, if $k$ is the size of
the scheme, and one test whether $K\cup\{(x,1)\}$ belongs to $\Fc$. If $\Fc$ consists of the
samples realizable by a class with $N$ members, this test takes time $O((k+1)N)$. The decoder can differ from
another one at locations that no sample with the retained set $K$ contains.
\citet[Lemma~13 and Remark~14]{cg} use the same principle for a given consistent learner,
where an example that is misclassified must change the retained set.

\subsection{Dimension Two}

\paragraph{The key without a list.}
Fix a total order of the finite labeled sets that comes from the order of $X$. For a
realizable $S$ let $K$ be the subset of $S$ with at most $13$ elements for which the pair
$(|V(K)|,K)$ comes first, where pairs are compared by the number and then by the set. This is the
key of $S$ in Appendix~\ref{sec:two}, if ties are broken there by the same order. Indeed, every later
family is contained in the earlier ones, so the keys are chosen in increasing order of these
pairs, and $S$ is processed at the first key that it contains. Suppose that $S$ contains a set $K'$ with at most $13$
elements that precedes the key $K$ of $S$. When $K$ was chosen, $K'$ was not in the current
family. So $K'$ contains an earlier key, and so does $S$, a contradiction.

So the family at the step of $K$ consists of the realizable sets of which no subset with at most
$13$ elements precedes $K$. Call it $\Fc^K$. Appendix~\ref{sec:two} uses $\Fc^K$ only through
the following facts. It is downward closed, its members are realizable, and
$|V(K')|\ge|V(K)|$ for each member $K'$ with at most $13$ elements. So the proof works for finite
$\Hc$ on every $X$, without a list of all keys, if one takes $\lambda=\beta_0/2$ with $\nu=2$ and
$\Delta=20$. For $|U|\le12$ the condition $K\cup U\in\Fc^K$ is a test of at most $2^{25}$ version
spaces.

\paragraph{The encoder.}
Go through all subsets of $S$ with at most $13$ elements, compute their version spaces as bit
vectors of length $N$, and take the key $K$. The orders in Appendix~\ref{sec:two} come from the
order of $X$ and from the list. For each location $x$ of $S$ outside $K$ test
if $K\cup\{(x,0)\}$ and $K\cup\{(x,1)\}$ belong to $\Fc^K$. This finds the ambiguous locations
of $S$. If there are none, $\kappa(S)=K$. Otherwise let $e$ be the first example of $S$ at one of
them. For each $i\le13$ let $f_i$ be the first member of $H_i$ in the list that errs at $e$.
For each location $x$ of $S$ compute the vector $c(x)$ and, for both labels $w$, the number of
hypotheses that fit $e$ and $(x,w)$.

Next compute $Y_1,Y_2,\dots$ in turn at the locations of $S$, together with the further
examples. Let $e_2,\dots,e_j$ be chosen, let $x$ be a location of $S$ outside $K$, and put
$U_w=K\cup\{e,e_2,\dots,e_j,(x,w)\}$ for $w\in\{0,1\}$. Then $x\in Y_j$ if and only if $U_0$ and
$U_1$ lie in $\mathcal S_j$. Indeed, a sample in $\mathcal S_j$ that contains $(x,w)$ contains
$U_w$, and \eqref{eq:further} applies. To decide if $U_w$ lies in $\mathcal S_j$, test if it
belongs to $\Fc^K$ and run the choice on it. All locations of $U_w$ are locations of $S$. So the
sets $Y_l$ with $l<j$, which this needs, are known there. By Lemma~\ref{lem:keys} there are at
most eleven rounds, and each needs at most $2n$ such tests.

When the choice ends, compute $C$ and $C'$ from the at most ten vectors $c(x_l)$, the cell of
each variable location of the last group, its orientation and the five counts $t_i(x)$. Here a
location $x\in Y_j$ is variable in the last group if and only if $x\notin Q_j$, because then
$U_0$ and $U_1$ lie in this group. In each of the two cells with a positive example compute
$\pi$ and the certificate. Then $\kappa(S)$ is the union of $K$, $\{e,e_2,\dots,e_j\}$ and the at
most two certificates, each of at most $19$ examples.

The first step takes time $O((n+1)^{13}N)$ up to a power of $\log((n+2)(N+1))$, since there are at most $(n+1)^{13}$ such
subsets. The numbers in $\phi$ and $\lambda$ have $O(N)$ bits. So all other steps take time
polynomial in $n$ and $N$.

\paragraph{Stability.}
Let $\kappa(S)\subseteq U\subseteq S$. Then $K\subseteq U$, and $K$ still comes first among
the subsets of $U$ with at most $13$ elements. So $U$ has the same key and the same family $\Fc^K$. As
shown in Appendix~\ref{sec:two}, it also has the same $e$, the same further examples and the same last
group. The cells, the orientations, the counts and compatibility depend only on these and on $\Hc$. In each cell the positive locations in $U$ lie between the
certificate and those in $S$. By Lemma~\ref{lem:mix} the certificate and $\pi$ are the same,
and with them the predictor. The scheme fits $S$ by the proof of Theorem~\ref{thm:two}, and so
\eqref{eq:decodable} holds for $\kappa$ on the realizable samples. The decoder of the Decoder Lemma
therefore predicts with one run of the encoder on at most $63$ examples and one test of
realizability. This proves the second part of the theorem.

\subsection{Every Fixed Dimension}

\paragraph{The rule.}
For $d=0$ retain nothing. Then \eqref{eq:decodable} holds, since no location is shattered. Let $d\ge1$. We change the rule of Section~\ref{sec:general} in three points. We use
$\lambda=\beta_0/2$ and the certificates above. We group samples by the set $K_1(S)$ of the
anchors in place of the prefix $C$. We use the predictor of the Decoder Lemma.

The order of $X$ gives all orders that the rule needs. Examples are ordered by their location and then by their label. Tests are
finite sets of examples, and we order them as the finite sets in Section~\ref{sec:compute}. Finite sets of tests are ordered from the
order of the tests in the same way. So on subsets of $S$ all comparisons use only the order of the locations of $S$.

In detail, let $S$ be a realizable sample. We define sets
$Z_1(S),\dots,Z_{2d}(S)\subseteq S$ one after the other, two for each of the $d$ steps of the
induction, beginning with the step from level $d+1$ to level $d$. Write
$D_j(S)=Z_1(S)\cup\dots\cup Z_j(S)$ and $\tau_j(S)=(Z_1(S),\dots,Z_j(S))$. Let
$\mathcal G_j(S)$ be the family of all realizable $S'$ with $\tau_j(S')=\tau_j(S)$. For odd $j$
let $X_j(S)$ be the set of the locations that occur with both labels in samples of
$\mathcal G_j(S)$, and put $X_{-1}(S)=X$. There is a current list of classes. At the beginning
it has the single entry $\Hc$.
\begin{itemize}
\item Let $j$ be odd. Restrict $S$ to $X_{j-2}(S)$ and run the $R$ rounds of
Section~\ref{sec:general} on this restriction with the current list. Let $Z_j(S)$ be the union
of all anchors and $C$ the prefix. The new list consists of the children $V_{i,z}$ with
$z\in C$.
\item Let $j$ be even. Restrict $S$ to $X_{j-1}(S)$ and run the screening of
Section~\ref{sec:general} on this restriction. Let $Z_j(S)$ be its final set $T^*$. The new
list consists of the surviving children, each restricted to its members that fit $T^*$.
\end{itemize}
If a list is empty, all later sets are empty. Put $\kappa(S)=D_{2d}(S)$.

\paragraph{(a) Certificates.}
If $D_j(S)\subseteq U\subseteq S$, then $\tau_j(U)=\tau_j(S)$, and the lists and prefixes up to this
point are the same for $U$ and $S$. We use induction on $j$. By hypothesis
$\tau_{j-1}(U)=\tau_{j-1}(S)$. So the current lists agree, and so do the sets $X_{j-2}$ for odd $j$ and
$X_{j-1}$ for even $j$. The restriction of $U$ therefore lies between $Z_j(S)$ and the restriction
of $S$. For odd $j$ the claim now is the argument of Section~\ref{sec:general} for $K_1$. For
even $j$ it is the argument there that $T^*$ certifies itself. In particular, with $U=D_j(S)$, the
prefix is a function of $\tau_j(S)$, so all samples in $\mathcal G_j(S)$ have the same lists and prefixes. For $j=2d$ we get
$\kappa(U)=\kappa(S)$ whenever $\kappa(S)\subseteq U\subseteq S$.

\paragraph{(b) Counts.}
The induction of Section~\ref{sec:general} works for these finer groups. Let $j$ be odd.
All samples in $\mathcal G_j(S)$ contain the same prefix $C$. Let $x\in X_j(S)$ and $(x,y)\in S$. Then
some $S_2\in\mathcal G_j(S)$ contains $(x,1-y)$ and all of $C$. We have $X_j(S)\subseteq X_{j-2}(S)$. For
$j=1$ this holds since $X_{-1}(S)=X$, and for $j\ge3$ since
$\mathcal G_j(S)\subseteq\mathcal G_{j-2}(S)$. So
$(x,1-y)$ and $C$ also lie in the restriction of $S_2$ to $X_{j-2}(S)$. This is all that the proof
of Lemma~\ref{lem:errors} uses about the group. Condition (F) stays true for a smaller family.
The rest of the step does not change, if $X_j(S)$ is not empty. Then the restrictions of the
samples in $\mathcal G_{j+1}(S)$ to $X_j(S)$ and the new list satisfy (F) and (D) at the next level, and
the sizes obey \eqref{eq:cost}. If $X_j(S)$ is empty, all later restrictions and all later sets
$Z_i(S)$ are empty. So $|\kappa(S)|\le f(d)$.

\paragraph{(c) Predictions.}
We show \eqref{eq:decodable} for the family of all realizable samples. Suppose that
$K\cup\{(x,0)\}$ and $K\cup\{(x,1)\}$ are realizable and that $\kappa$ maps both to $K$. By (a)
with $U=K$ both have the same $\tau_{2d}$ as $K$. So $x$ occurs with both labels in samples of
$\mathcal G_{2d}(K)$, and hence $x\in X_j(K)$ for every odd $j$. By (b) the restrictions of the
samples in $\mathcal G_{2d}(K)$ to $X_{2d-1}(K)$ and the final list satisfy (F) and (D) at level
one. By the base case no location is variable in this family. But $x$ is, a contradiction. So the
Decoder Lemma gives a decoder.

\paragraph{(d) Membership in $X_j$.}
Let $j$ be odd, $x\in X$ and $y\in\{0,1\}$. Then $(x,y)$ belongs to some sample in $\mathcal G_j(S)$ if
and only if $U=D_j(S)\cup\{(x,y)\}$ is realizable and $\tau_j(U)=\tau_j(S)$. One direction is
clear. For the other one let $S_2\in\mathcal G_j(S)$ contain $(x,y)$. Then
$D_j(S_2)=D_j(S)\subseteq U\subseteq S_2$, and (a) applies. So $x\in X_j(S)$ is decided by the values
of $\tau_j$ at two sets with at most $f(d)+1$ elements.

\paragraph{Running time.}
The parameters $R$, $p$, $s$ of all steps and the lengths of the lists, which are at most
$a_d\cdots a_1$, depend only on $d$. Let $|S|=n$. For odd $j$ each of the $R$ rounds considers at
most $(n+1)^p$ tests. It computes their ranks from bit vectors of length $N$, solves one convex
quadratic program with at most $(n+1)^p+1$ variables and numbers of $O(m\log(m+2)N)$ bits, where $m$ is the
length of the list, and solves at most $(n+1)^p$ linear feasibility problems. The length of the input of each of
these problems is at most a constant times a power of $n+1$, both depending on $d$, times a power of $N$ whose exponent does not
depend on $d$. Then it finds the
first subset $\mathcal A_0$ of the anchors as in Lemma~\ref{lem:thin}. Since there are at most $L(m)$ anchors, the number of
comparisons for this is bounded in terms of $d$. For even $j$ the screening makes at most $ma$ replacements, since each
of them removes a survivor. Each is found among at most $(n+1)^s$ tests. By (d) the
restriction of $S$ to $X_j(S)$ needs the values of $\tau_j$ at $2n$ sets with at most $f(d)+1$
elements. The computation of $\tau_j$ needs only the sets $X_i$ with $i<j$. So this recursion ends, and on
sets with at most $f(d)+1$ elements it takes time $N^{O(1)}$, with a factor that depends on $d$ and an
exponent that does not. Altogether the encoder runs in time $C_d(n+1)^{C_d}N^c$. By the Decoder
Lemma a prediction is one run on at most $f(d)+1$ examples and one test of realizability, which takes
time $C_dN^c$ if $C_d$ is large enough. \qed

\paragraph{What Lean proves here.}
Lean has the rule of this section for every $d$ and every finite class on any domain, with (a) to (d).
Its size is at most $f(d)$, its retained sets stay fixed under deletions, and with the decoder of the
Decoder Lemma it fits every realizable sample. The formal rule finds the anchors of a round in another
way. Its scores are the numbers $|V_i(P\cup T)|$ of fitting hypotheses in place of the ranks, and smaller
scores are better. So its equilibrium can be another point than in the text, with the same guarantees. The rule takes the first set of at most $L(m)$ available tests whose own equilibrium satisfies
\eqref{eq:eq} at every available test. By uniqueness this is the equilibrium of all available tests for
these scores.

Lean also has the encoder for dimension two as an explicit rule. For every finite $\Hc$ with
$\vc(\Hc)\le2$ on any domain, and for all fixed orders, it retains at most $62$ examples, its retained sets
stay fixed under deletions, and with the decoder of the Decoder Lemma it fits every realizable sample.
The formal rule differs from the text in two searches. To find $C$ and $C'$, it takes the first set of
keys such that this set and its complement have at least five elements and each $c(x_l)$ is constant on
one of the two. Then $C$ and $C'$ are the first subsets with five elements of this set and of its
complement. The certificate of a cell is the first set of at most $19$ positive locations of the sample
in this cell whose own equilibrium satisfies \eqref{eq:eq} at all these positive locations. Lean proves
that a set of at most $19$ of them has this property exactly if $\pi$ lies in the convex hull of its image, as in
Lemma~\ref{lem:mix}.

\paragraph{Costs in Lean.}
Lean bounds cost functions that are written next to the two rules and add up their loops. The lookup of a
label, a comparison and an operation with a count of hypotheses or examples cost one. The comparison of
two sets, or of two sets of tests, is charged the largest number of examples or locations that they can
contain plus a constant, although the orders are arbitrary. The enumeration of subsets and the union of
the retained parts are free, and a value of an earlier step that is used again is counted once.

Call it an \emph{acceptance test} to compute the equilibrium of one set of tests or of positive locations
and to decide \eqref{eq:eq} at one element. Lean has a procedure for this, written as a mathematical
definition with a value and a cost, not as code that can be run. It goes through the subsets of the given
set and checks the signs of integers that are computed from determinants. Lean proves that its answer is
right. The cost counts the bit operations of all additions, multiplications, changes of sign and sign
tests of integers, with the school method. A sum of scores is charged only its number of terms plus one. The
enumeration of subsets, index sets and rows, the counters and exponents of powers, and one binomial
coefficient are free. If the size of the set and the number of scores are bounded and all scores are at
most $N$, this cost is at most a constant times $(N+1)^2$.

With these conventions Lean proves the following for every realizable $S$. For every $d$ there is a constant
$C_d$ such that the encoder costs at most $C_d(|S|+1)^{C_d}(N+1)^3$ and a prediction from its retained set at
most $C_d(N+1)^3$. For $d=2$ there is a constant $C$ such that the encoder of size $62$ costs at most
$29(|S|+1)^{13}N+C(|S|+1)^{20}N^2$ and a prediction from its retained set at most $CN^2$. The second term has the larger exponent of $|S|+1$, because the formal rule
searches for the certificates among all sets of at most $19$ positive locations. The encoder in the text
finds them by greedy deletion.

These bounds have the form of the Running Time Theorem, but they are not a formal proof of it, because
no theorem in Lean says that a machine or a program runs the rules at this cost. That the quadratic
program and the linear feasibility problems can be solved in polynomial time is not in Lean, either. The
formal rules use searches instead.

\section{Guide to the Formal Proofs}\label{app:guide}
Start with \id{Compression/KeepMain.lean} for the main theorem.
The Lean project is in the folder \id{anc/lean} of the ancillary files of this preprint. The proofs of the
Main Theorem, Proposition~\ref{prop:delete} and Theorems~\ref{thm:cons}, \ref{thm:two} and~\ref{thm:all} are separate files there. The
command \id{python3 unpack.py} in this folder adds all other files of the project. The project uses Lean 4.19.0 and Mathlib at the tag \id{v4.19.0}.
After this command, run \id{lake update}, \id{lake exe cache get}, \id{lake build}
and \id{lake env python3 verify.py}.
File names below refer to modules under \id{Compression}.
The declarations use the same namespace, with further qualification
where indicated.

\subsection*{What the Proofs Take from Wu's Library}
The development builds on version 2.1.0 of the public Lean library that
accompanies \citet{wu}. The file \id{lakefile.toml} pins it to commit
\id{6486f4c}, and \id{lake update} fetches it. It is not part of our files.
Its module \id{StableCompression.Basic} defines samples, rules and supports,
and we use these definitions throughout. The proofs also use theorems from
this library.
\begin{itemize}
\item The Main Theorem, Proposition~\ref{prop:delete} for classes, Theorem~\ref{thm:cons}
and Theorem~\ref{thm:all} use two elementary lemmas on
images of samples from \id{Basic}, namely \id{send_mono} and \id{small_lift}.
Theorem~\ref{thm:two} uses only \id{send_mono}.
\item Theorem~\ref{thm:grid} uses lemmas from \id{Basic}, the proper
rule (module \id{Proper}), the finite comparison reduction (modules
\id{Order} and \id{Local}) and lemmas from Wu's lower bound (modules
\id{Counting}, \id{Rows}, \id{Shift}, \id{Translate}, \id{Window} and
\id{Lower}).
\item The constraint on $f$ in Section~\ref{sec:limits} also uses the bound on the VC
dimension of the grid (module \id{Dimension}) and the description of
realizable grid samples by thresholds (module \id{Schemes}).
\item Of the claims without a number, the order of the lower bound, \eqref{eq:grow} and the sharper forms use
these modules, and the one on $r+1$ stored examples uses \id{Ramsey}. The others use at most the two lemmas on images.
\end{itemize}

\subsection*{How to Check the Main Proof}
The parameters at index $d$ belong to level $d+1$.
In particular, evaluating the budget at a single parent yields $f(d)$.
The proofs of the numbered statements never evaluate the large numerical values. Only the modules
\id{SizeSteps} and \id{SizeValues} compute them, with exact integers.
Lean uses the same constants as Table~\ref{tab:param}.

After a fresh build, \id{Replay.lean} rechecks all proofs and dependencies in an empty kernel environment. Only \id{propext}, \id{Classical.choice} and \id{Quot.sound} are allowed as axioms, with types checked against Lean's \id{Init} library.

The verifier checks that the Main Theorem and every numbered theorem, lemma and proposition in
this paper have a guide entry, and it resolves the declarations in Lean. Comparing the formal
statements with the mathematical text is a separate step. The audit includes generated
declarations and private helpers. The replay follows dependencies into the libraries and rejects
unapproved axioms and dependencies on unsafe or partial implementations.

\subsection*{What Is Not Formalized}
The following statements are proved by hand in the text or cited. No numbered theorem, lemma or proposition is among them.
\begin{itemize}
\item The Running Time Theorem of Appendix~\ref{app:time}. Lean has both rules with their size, fit and
stability, and bounds for cost functions that are written next to them. No theorem says that a machine or
a program runs the rules at this cost. The solution of convex quadratic programs and of linear
feasibility problems in polynomial time and the bound on the length of $\pi$ in Section~\ref{sec:compute} are not formalized, either.
\item The size $m=O((d+\log(1/\delta))/\zeta)$ in the paragraph on constant error in
Appendix~\ref{app:delete}, which is a theorem of \citet{hanneke}. Lean has the paragraph for every
learner with such a guarantee, and for our own learner on a countable domain, with $f(d)$ in place of $d$.
\item Theorem~12 of \citet{yg}. The sharper forms of \eqref{eq:gap} and \eqref{eq:grow} in
Appendix~\ref{app:lower} are proved in Lean with this theorem as a hypothesis.
\item Short remarks that no proof uses and that Tables~\ref{tab:claims} and~\ref{tab:claimsapp} do not
list, and comparisons with bounds, definitions and running times of other authors.
\end{itemize}

\subsection*{The Main Theorem}
The theorem \id{fixed_set_compression} uses only standard types in
its statement. It quantifies over Boolean functions, an encoder and a
decoder, and spells out the shattering condition and the fixed retained set. In
the internal formulation a binary function is a predicate.
The same bound is used in both formulations. Domains range over \id{Type},
that is, \id{Type 0}. The definition \id{Steady} is the property \eqref{eq:rule}
for a retained set and any output. It serves for rules and for certificates of a
choice.

The declaration \id{Equilibrium.steady_selection} is Lemma~\ref{lem:mix}. As in the text, the fixed order
appears in its proof. For the order of Appendix~\ref{app:time} the certificate is in \id{certificate_steady}. The declaration
\id{SparseRanks.mixed_ranks} has the value $m/40$ in place of
$m/32$. This suffices for \id{sparse_ranks}, which states Lemma~\ref{lem:thin}
with the printed constants. The declarations \id{keep_reduction} and
\id{keep_compactness} are the two printed steps and serve
Theorem~\ref{thm:two}. The Main Theorem uses the same two steps for locally
realizable samples, \id{keep_signatures} and \id{keep_everywhere} in the module
\id{KeepTransfer}.

\begin{center}
\begin{minipage}{\textwidth}\centering\small
\captionsetup{hypcap=false}\captionof{table}{Lean declarations for the dimension induction and the passage to arbitrary domains.}
\begin{tabular}{@{}lll@{}}
\toprule
Claim & Module & Declaration\\
\midrule
Main theorem & \id{KeepMain} & \id{fixed_set_compression}\\
Main theorem with the bound $f$ & \id{KeepMain} & \id{fixed_set_bool}\\
Sequences & \id{KeepCredit} & \id{fixed_set_sequences}\\
Predictions in the class & \id{InClass} & \id{in_class_lower}, \id{points_dim}\\
Rules with fixed retained sets & \id{Keeping} & \id{Steady}, \id{Keeps}, \id{KeepLearn}\\
Bound $f$ & \id{KeepInduction} & \id{keepBound}\\
Lemma~\ref{lem:skew} & \id{Majority} & \id{Majority.turn_skew}, \id{Majority.win}\\
Lemma~\ref{lem:mix}, existence & \id{Equilibrium} & \id{Equilibrium.exists_balanced}\\
Lemma~\ref{lem:mix}, uniqueness & \id{Equilibrium} & \id{Equilibrium.Balanced.unique}\\
Lemma~\ref{lem:mix} & \id{Equilibrium} & \id{Equilibrium.steady_selection}\\
Lemma~\ref{lem:thin}, game & \id{SparseRanksGame} & \id{SparseRanks.mixed_ranks}\\
Lemma~\ref{lem:thin}, selection & \id{SparseRanks} & \id{sparse_ranks}\\
Lemma~\ref{lem:compare}, anchors & \id{KeepRanks} & \id{steady_ranks}\\
Lemma~\ref{lem:compare} & \id{KeepRanks} & \id{steady_rank_selection}\\
One round & \id{KeepRounds} & \id{Rounds.keep_round}\\
All rounds & \id{KeepRounds} & \id{Rounds.keep_iterate}\\
Grouping, variable parts & \id{Keeping} & \id{keep_group}, \id{keep_variable}\\
Induction hypotheses & \id{KeepInduction} & \id{Levels.Spread}, \id{Levels.Uniform}\\
Base case & \id{KeepInduction} & \id{Levels.base_uniform}\\
Number $N$ & \id{KeepInduction} & \id{Levels.steps}, \id{Levels.steps_spec}\\
First-error count & \id{FirstError} & \id{first_error_count}\\
Lemma~\ref{lem:errors}, shattering & \id{KeepInduction} & \id{Levels.few_children}\\
Lemma~\ref{lem:errors}, fitting & \id{KeepInduction} & \id{Levels.many_hits}\\
First error in a round & \id{FirstError} & \id{first_error_fits}\\
Lemma~\ref{lem:errors}, new witnesses & \id{Prefix} & \id{Rounds.add_exposure}\\
Surviving children & \id{ScreenFamily} & \id{screen_family}\\
Restriction to survivors & \id{KeepInduction} & \id{Levels.screened}\\
Recurrence \eqref{eq:cost} & \id{KeepInduction} & \id{Levels.valid_next}\\
Induction & \id{KeepInduction} & \id{Levels.level_valid}\\
Growth of $f$ & \id{KeepGrowth} & \id{keepBound_lower}, \id{keepBound_upper}\\
One parent & \id{KeepInduction} & \id{Levels.single_start}\\
First preimages & \id{KeepPass} & \id{keeps_pull}, \id{keep_reduction}\\
Arbitrary classes & \id{KeepPass} & \id{keep_compactness}\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

\subsection*{Deletions, Consequences, Small Dimension, All Samples and Grids}
The declaration \id{few_deletions} bounds the numbers of the retained sets and of the
predictors by $(k+1)^r$. The bound $1+k+\dots+k^r$ is in
\id{few_deletions_geometric}. The declarations \id{one_deletion} and \id{core_more} bound twice the number
of examples in the core. In \id{SharpCore} a word is a list that starts with its last letter. The declaration \id{core_counting} is the inequality
$2^n\le(2n+1)^M$, and \id{finite_dimension_tfae} is the equivalence in Sections~1
and~\ref{sec:unlearn}, with the case $r=0$ as a third equivalent condition. The declaration \id{all_samples_bool} bounds the size by the number of errors of
every hypothesis, which is the same as the bound with the least number.

The declaration \id{transfer} states the last property in the transfer principle for sets $\Theta_0$ with one
element. The parts (a) to (c) of Theorem~\ref{thm:cons} use only this case.

The declaration \id{regression_of} turns stable binary schemes of any size
$k$ for dimension $d$ into exact regression schemes of the same size. Lean defines the
graph dimension and the pseudo-dimension by a function on the shattered points
(\id{GraphShat} and \id{PseudoShat}). The values agree with those of
Section~\ref{sec:limits}, because a set of pairs that is shattered there contains
no point twice. The declarations \id{Side.graph_dimension} and \id{Side.pseudo_dimension} prove this.

The declaration \id{OneLess.compatibility_rule} is Lemma~\ref{lem:test}. It rests on
\id{OneLess.steady_majority}, the certified comparison with at most
$2\binom{2\nu+1}\nu-1$ retained elements. The declaration
\id{SixtyTwo.cell_rule} applies the same step to all cells at once, and
\id{SixtyTwo.selection_nineteen} gives $19$ examples per cell.

\begin{center}
\begin{minipage}{\textwidth}\centering\small
\captionsetup{hypcap=false}\captionof{table}{Lean declarations for all other results.}
\begin{tabular}{@{}lll@{}}
\toprule
Claim & Module & Declaration\\
\midrule
Proposition~\ref{prop:delete} & \id{Deletions} & \id{few_deletions}\\
Proposition~\ref{prop:delete}, classes & \id{Deletions} & \id{few_deletions_bool}\\
Only the predictor fixed & \id{Deletions} & \id{few_deletions_output}\\
Core of $r+1$ examples, $\vc\le1$ & \id{Deletions} & \id{few_deletions_dimension_one}\\
Core for $\vc\le2$ & \id{SixtyTwo} & \id{SixtyTwo.few_deletions_two}\\
Core for $\vc\le2$, node count & \id{SixtyTwo} & \id{SixtyTwo.few_deletions_two_nodes}\\
Successive requests & \id{Deletions} & \id{core_works}, \id{core_after}\\
Counting bound for cores & \id{Deletions} & \id{core_counting}\\
Finite VC dimension and cores & \id{Deletions} & \id{finite_dimension_tfae}\\
\midrule
First generators & \id{KeepTransfer} & \id{Steady.generate}\\
Limit along an ultrafilter & \id{KeepTransfer} & \id{Steady.limit}\\
Transfer principle & \id{KeepLabels} & \id{transfer}\\
Theorem~\ref{thm:cons} (a) & \id{KeepLabels} & \id{multiclass}\\
Theorem~\ref{thm:cons} (b) & \id{KeepLabels} & \id{regression}\\
Theorem~\ref{thm:cons} (b), any size & \id{KeepLabels} & \id{regression_of}\\
Theorem~\ref{thm:cons} (c) & \id{KeepLabels} & \id{robust}\\
Theorem~\ref{thm:cons} (d) & \id{KeepCredit} & \id{credit}, \id{credit_all}\\
Clipped predictions & \id{KeepLabels} & \id{LabelScheme.clip}\\
Locally realizable samples & \id{KeepMain} & \id{keep_partly}, \id{testSize_le}\\
One and two credits, $\vc\le1$ & \id{KeepCredit} & \id{credit_one}\\
\midrule
Theorem~\ref{thm:two}, $\vc\le1$ & \id{SmallOne} & \id{fixed_one}, \id{fixed_one_bool}\\
Size zero fails & \id{SmallBool} & \id{one_needed}\\
Theorem~\ref{thm:two}, $\vc\le2$ & \id{SixtyTwo} & \id{SixtyTwo.fixed_two}, \id{SixtyTwo.fixed_two_bool}\\
Theorem~\ref{thm:two}, finite class & \id{SixtyTwo} & \id{SixtyTwo.fixed_two_domain}\\
Key selection & \id{SmallCells} & \id{keep_select}\\
Lemma~\ref{lem:replace} & \id{Cells} & \id{cell_transfer}, \id{split_decrease}\\
References that err at $e$ & \id{SixtyTwo} & \id{SixtyTwo.wrong}\\
Lemma~\ref{lem:fewest} & \id{SixtyTwo} & \id{SixtyTwo.fewest}, \id{SixtyTwo.no_cross}\\
Lemma~\ref{lem:keys} (a) & \id{SixtyTwo} & \id{SixtyTwo.levels}\\
Lemma~\ref{lem:keys} (b) & \id{SixtyTwo} & \id{SixtyTwo.laminar_card}, \id{SixtyTwo.at_most_ten}\\
Lemma~\ref{lem:keys} (c) & \id{SixtyTwo} & \id{SixtyTwo.centre}, \id{SixtyTwo.two_cells}\\
Certified choice of an example & \id{SixtyTwo} & \id{SixtyTwo.pick_rule}\\
Lemma~\ref{lem:scores}, (i) & \id{Owners} & \id{Owners.missing}\\
Lemma~\ref{lem:scores}, (ii) & \id{SixtyTwo} & \id{SixtyTwo.reverse_errs}\\
Lemma~\ref{lem:scores} & \id{SixtyTwo} & \id{SixtyTwo.few_bad}\\
Lemma~\ref{lem:test} & \id{OneLess} & \id{OneLess.compatibility_rule}\\
Lemma~\ref{lem:test}, size of the certificate & \id{OneLess} & \id{OneLess.sparse_majority}, \id{OneLess.steady_majority}\\
Rule in the cells, one step & \id{SixtyTwo} & \id{SixtyTwo.cell_rule}, \id{SixtyTwo.step}\\
\midrule
Lemma~\ref{lem:local} & \id{SixtyTwo} & \id{SixtyTwo.keep_local_two}\\
Least number of errors & \id{AllSamples} & \id{errors}, \id{errors_attained}, \id{errors_zero}\\
Removing the sets $W_i$ & \id{AllSamples} & \id{peel_works}, \id{all_samples}\\
Theorem~\ref{thm:all}, $\vc\le d$, $d\ge2$ & \id{AllSamples} & \id{all_samples_bool}\\
Theorem~\ref{thm:all}, $\vc\le1$ & \id{AllSamples} & \id{all_samples_one_bool}\\
Theorem~\ref{thm:all}, $\vc\le2$ & \id{SixtyTwo} & \id{SixtyTwo.all_samples_two_bool}\\
Deletions from any finite sample & \id{OneLess} & \id{few_deletions_all_samples}\\
The same for $\vc\le2$ & \id{SixtyTwo} & \id{SixtyTwo.few_deletions_all_samples_two}\\
\midrule
Theorem~\ref{thm:grid} & \id{Results} & \id{finite_sandwich}\\
Lemma~\ref{lem:overlap} & \id{Overlap} & \id{Signed.signed_overlap}\\
Signed grid bound & \id{Lower} & \id{Signed.signed_grid_bound}\\
Constraint \eqref{eq:gap} on $f$ & \id{Results} & \id{necessary_growth}\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

In the module \id{SixtyTwo} the vector $c(x)$ is given by the set of the keys whose reference
differs at $x$ from the reference of a fixed key, as the sets $R_l$ in the proof of
Lemma~\ref{lem:keys}. So a vector and its complement are the same. Two vectors do not cross exactly if
their sets are nested or disjoint (\id{Side.near_iff}). The further examples are
chosen among all examples whose set is new, not trivial, and nested with or disjoint from the earlier ones.
At variable locations the last condition holds by Lemma~\ref{lem:keys}~(a), which is an
invariant in the induction of \id{SixtyTwo.levels}. The two cells come from a set of five to eight
keys and its complement. The explicit rule of Appendix~\ref{app:time} is in the namespace \id{Second}. It
uses the same sets, but it chooses the further examples at the locations of $Q_j$, as in the text.

The declarations for Lemma~\ref{lem:fewest} assume two facts that its proof derives from $x\in Q_j$ and the choice of $e_{j+1}$. For
each label $w$ some hypothesis fits $e$ and $e_{j+1}$ and has the label $w$ at $x$, and at least as many hypotheses fit $e$ and
$(x,w)$ as fit $e$ and $e_{j+1}$. This derivation is in the proof of \id{Second.vectors}. The first
assertion of Lemma~\ref{lem:scores} is a step in the proof of \id{SixtyTwo.cell_rule}.

Theorem~\ref{thm:grid} is the second part of \id{finite_sandwich}, where \id{rate} is $R$. The first part spells out
the budget with the definition \id{NoAdvice} in the module \id{Main}. It asks for an encoder and a decoder on
$[N]^M$ that retain at most $k$ examples of every separated sample, fit it, and keep the predictor if
discarded examples are deleted. The word separated stands for \id{Stable.Sep} from Wu's library, and
\id{grid_realized} in the module \id{Results} proves that this means realizable by the grid class.

For arbitrary sequences \id{credit} bounds the number of credited examples by the
larger one of $f(d)$ and the test size. By \id{testSize_le} this is $f(d)$ for
$d\ge2$, as \id{credit_all} states.

\subsection*{Claims Without a Number}
Tables~\ref{tab:claims} and~\ref{tab:claimsapp} list declarations for claims in the running text and in
the appendices. Some of them need an explanation.

\emph{Values.} The first step of the recurrence has
$N=225{,}898$, so $a_1=2^{24}N=3{,}789{,}939{,}539{,}968$ and
$f(1)=(6R+1)N=44{,}413{,}579{,}882$. The second step has $N=469{,}138$, so
$a_2\approx5.65\cdot10^{37}$, and $\lfloor\log_2f(2)\rfloor=2a_2-29$. The script
\id{values.py} in the Lean project prints these numbers, too, but for $\log_2f(2)$ only an approximation. The exact floor is proved in
\id{log_keepBound_two}.

\emph{Growth.} The asymptotic formulas and their derivation are at the end of Appendix~\ref{app:lower}. In
Lean the quotient of $\log_2f(d)$ and
$a_2\cdots a_d$ differs from $2$ by at most $40/d$ for $d\ge2$. The bounds
$12\cdot2^d\le\log_2\log_2f(d)\le92\cdot2^d$ for $d\ge2$ are
\id{keepBound_lower} and \id{keepBound_upper}. The order of the lower bound has the form
$f(d)\ge\frac25\,2^{d/2}/d^{1/4}$ for every $d\ge1$.

\emph{Learning.} The declarations \id{stable_learning} and \id{stable_info} prove the cited bounds of
\citet[Theorem~15]{bousquet} and \citet[Theorem~3.4]{hagunified} in the form that we use. In \id{stable_risk} the
constant is $4$. The first and the third assume that the set of all pairs of a sample and a wrongly
labeled example is measurable. This holds on countable domains with all subsets measurable. There
\id{credit_learns_countable_any} is the statement for every $d$. For $d\ge2$ the declaration
\id{credit_learns_countable} in the same module also bounds the credits by $f(d)$ on every sequence. For finite classes with measurable members
\id{credit_learns_finite} needs no such assumption and also states that the predictors are measurable.

\emph{Examples.} The class of \id{Second.Example.rule_chooses} is another one than in \id{Five.two_wins}.
For every order of the finite labeled sets the rule chooses its thirteen keys as the key of the sample.
The points $x$ and $y$ of this sample are ambiguous and compatible, $x$ is labeled negative and $y$
positive, and five of the sets $H_i$ have members with the pattern $00$. Shared sets $H_{ij}$ give two wins
in five comparisons, and owners three. Lean does not show that the rule compares $x$ and $y$ in one of its cells. The declaration \id{Side.agnostic_unstable} uses the two constant functions on five
points and the scheme that keeps the first example. It holds for every choice of the best hypotheses.

\emph{Appendix~\ref{app:time}.} The declarations in the namespaces \id{Explicit}, \id{Clock} and
\id{Second} take first elements in arbitrary fixed linear orders. The declarations \id{Clock.cost_bound}
and \id{Second.cost_bound_two} state the size, the fit and the stability of the two rules together with
the bounds on their cost functions. In \id{Explicit.operation_count} the cost of an acceptance test is a
variable \id{acc}. The hypothesis \id{YanGan} of \id{claim_cost_sharper} and \id{necessary_growth_sharper} is
Theorem~12 of \citet{yg}. In \id{FiniteChecks} all points and indices start at zero.

\begin{center}
\begin{minipage}{\textwidth}\centering\small
\captionsetup{hypcap=false}\captionof{table}{Lean declarations for claims without a number in Sections~1, \ref{sec:selection} and~\ref{sec:limits} and in Appendices~\ref{sec:two}, \ref{app:lower} and~\ref{app:guide}.}\label{tab:claims}
\begin{tabular}{@{}lll@{}}
\toprule
Claim & Module & Declaration\\
\midrule
Figure~\ref{fig:line}, rule and core & \id{Remarks} & \id{left_steady}, \id{left_fits}, \id{left_core}\\
Risk of a stable scheme, Section~1 & \id{LearnCredit} & \id{stable_risk}\\
Leave-one-out test, Section~1 & \id{Remarks} & \id{leave_one_out}\\
At most one error class shatters a set & \id{Remarks} & \id{one_error_class}\\
Table~\ref{tab:first} & \id{FiniteChecks} & \id{table_rows}, \id{table_shattered}\\
Table~\ref{tab:first}, predictions on $\{3,4\}$ & \id{FiniteChecks} & \id{table_restricted}\\
Locations $3$, $4$ and tests $(3,0)$, $(3,1)$ & \id{FiniteChecks} & \id{table_variable}, \id{table_fits}\\
Rankings $abc$, $bca$, $cab$, Section~\ref{sec:selection} & \id{FiniteChecks} & \id{cyclic_majority}\\
Several unbeaten mixtures, Section~\ref{sec:selection} & \id{ShortRemarks} & \id{Side.several_mixtures}\\
Graph and pseudo-dimension, Section~\ref{sec:limits} & \id{ShortRemarks} & \id{Side.graph_dimension}, \id{Side.pseudo_dimension}\\
\midrule
Both values of $N$ & \id{SizeSteps} & \id{steps_first}, \id{steps_second}\\
$a_1$, $a_2$ & \id{SizeValues} & \id{first_values}, \id{tol_second}\\
$f(0)$, $f(1)$ & \id{SizeValues} & \id{keepBound_zero}, \id{keepBound_one}\\
$\lfloor\log_2f(2)\rfloor$ & \id{SizeValues} & \id{log_keepBound_two}\\
Asymptotic formulas for $N$, $a_{\ell+1}$ & \id{SizeAsymptotics} & \id{steps_theta}, \id{tol_theta}\\
Asymptotic formula for $\log a_\ell$ & \id{SizeAsymptotics} & \id{log_tol_theta}\\
$\log_2f(d)=(2+o(1))a_2\cdots a_d$ & \id{SizeAsymptotics} & \id{log_size_limit}, \id{log_size}\\
Certificates of a size independent of $m$ & \id{FlatCertificates} & \id{flat_doubly}\\
Order $2^{d/2}/d^{1/4}$ of the lower bound & \id{SizeOrder} & \id{size_order}\\
Bound \eqref{eq:grow}, also for other tolerances & \id{ClaimCost} & \id{claim_cost_paper}, \id{claim_cost}\\
$c(m)$ for infinitely many $m$ & \id{ClaimCost} & \id{claim_cost_often}\\
Sharper form of \eqref{eq:gap} & \id{ClaimCost} & \id{necessary_growth_sharper}\\
Sharper form of \eqref{eq:grow} & \id{ClaimCost} & \id{claim_cost_sharper}\\
\midrule
Size zero fails for two hypotheses & \id{FiniteChecks} & \id{two_hypotheses}\\
Numbers ten and thirteen, Lemma~\ref{lem:keys} & \id{FiniteChecks} & \id{ten_attained}, \id{twelve_fail}\\
Shared sets $H_{ij}$, Lemma~\ref{lem:scores} & \id{FiveScores} & \id{Five.two_wins}, \id{Five.dimension}\\
The same with the choice of the key & \id{KeyExample} & \id{Second.Example.rule_chooses}\\
Crossing vectors and their sets & \id{ShortRemarks} & \id{Side.near_iff}, \id{Side.cross_compl}\\
Equal and complementary vectors & \id{ShortRemarks} & \id{Side.same_iff}\\
Trivial vectors & \id{ShortRemarks} & \id{Side.flat_iff}, \id{Side.trivial_cross}\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

The declaration \id{finite_sandwich} contains Theorem~\ref{thm:grid} and also an upper bound for grids that
this paper does not state. In Lean the number $R(M)$ is finite by this upper bound. The Lean project contains proofs of further statements on which no statement of this paper
depends. Among them are earlier versions with larger bounds in dimension two or in which only
the predictor is fixed, reductions of the problem to smaller families of samples, and
criteria for the extension of a rule from small samples to all samples.

\begin{center}
\begin{minipage}{\textwidth}\centering\small
\captionsetup{hypcap=false}\captionof{table}{Lean declarations for claims without a number in Appendices~\ref{app:cons}, \ref{app:menu} and~\ref{app:time}.}\label{tab:claimsapp}
\begin{tabular}{@{}lll@{}}
\toprule
Claim & Module & Declaration\\
\midrule
Second count of predictors and core & \id{SecondCount} & \id{second_count}, \id{core_nodes}\\
One deletion, $k(k+3)/2$ examples & \id{OneDeletion} & \id{one_deletion}\\
One deletion, $2{,}015$ examples for $\vc\le2$ & \id{OneDeletionTwo} & \id{one_deletion_two}\\
Resulting bound on $|C_r|$ & \id{CoreMore} & \id{core_more}\\
Rule with a core of $\binom{r+k+1}k-1$ elements\rule[-5pt]{0pt}{5pt} & \id{SharpCore} & \id{path_steady}, \id{path_core}, \id{words_card}\\
The bound for one deletion is attained & \id{SharpCore} & \id{one_deletion_sharp}\\
Smallest core if $g_T$ determines $\kappa(T)$ & \id{SharpCore} & \id{core_least}\\
Thresholds need $r+1$ stored examples & \id{ThresholdMemory} & \id{Thresholds.threshold_memory}\\
Constant error & \id{ConstantError} & \id{constant_error}, \id{constant_error_own}\\
Learning guarantee of a stable scheme & \id{Learning} & \id{stable_learning}\\
Learning with credits, countable domain & \id{LearnCredit} & \id{credit_learns_countable_any}\\
Learning with credits, finite class & \id{FiniteClass} & \id{credit_learns_finite}\\
Conditional mutual information & \id{StableInfo} & \id{stable_info}, \id{class_info}\\
Growth with $e(S)$ & \id{ErrorGrowth} & \id{errors_counting}, \id{errors_growth}\\
Agnostic compression without stability & \id{ErrorGrowth} & \id{agnostic_scheme}\\
The agnostic choice need not be stable & \id{ShortRemarks} & \id{Side.agnostic_unstable}\\
The scheme of this example & \id{ShortRemarks} & \id{Side.constants_scheme}\\
\midrule
Explicit $\lambda$ & \id{ExplicitGap} & \id{explicit_gap}\\
Lemma~\ref{lem:compare} with this $\lambda$ & \id{ExplicitRanks} & \id{Explicit.explicit_selection}\\
Its step for $2\nu+1$ scores & \id{ExplicitRanks} & \id{Explicit.not_accepted}\\
The quadratic program & \id{EquilibriumProgram} & \id{program_solves}\\
The point $\pi$ is rational & \id{EquilibriumRational} & \id{rational_equilibrium}\\
Greedy deletion & \id{GreedyOrder} & \id{firstWith_spec}, \id{greedyChecks_eq}\\
The certificate & \id{EquilibriumProgram} & \id{certificate_spec}, \id{certificate_steady}\\
Size of the certificate & \id{EquilibriumProgram} & \id{certificate_majority}\\
Decoder Lemma & \id{Decoder} & \id{decoder_lemma}, \id{decoder_realizable}\\
Where two decoders can differ & \id{ShortRemarks} & \id{Side.decoders_agree}\\
Example with two decoders & \id{ShortRemarks} & \id{Side.decoders_differ}\\
The key without a list, finite $X$ & \id{KeyOrder} & \id{family_eq}, \id{processed}\\
$N\le(M+1)^d$ & \id{KeyOrder} & \id{class_size}\\
Subsets with at most $13$ of $63$ examples & \id{SizeValues} & \id{subsets_thirteen}\\
All subsets of $S$ are tests, small $S$ & \id{ShortRemarks} & \id{Side.all_subsets}\\
Every fixed dimension, the rule & \id{EveryDimension} & \id{Explicit.explicit_rule}\\
The rule with its decoder & \id{EveryDimension} & \id{Explicit.explicit_scheme}\\
Every fixed dimension, (a) & \id{StageNext} & \id{Explicit.stage_steady}\\
Every fixed dimension, (b) & \id{StageNext} & \id{Explicit.next_good}, \id{Explicit.next_size}\\
Every fixed dimension, (c) & \id{EveryDimension} & \id{Explicit.encoder_spec}\\
Every fixed dimension, (d) & \id{Stage} & \id{Explicit.stage_member}\\
\midrule
Dimension two, the rule with its decoder & \id{TwoScheme} & \id{Second.scheme_two}\\
Its decoder, as in the Decoder Lemma & \id{TwoLinks} & \id{Second.decode_iff}\\
Its key & \id{TwoKey} & \id{Second.key_eq}\\
Its key is the one of the list & \id{TwoLinks} & \id{Second.key_processed}\\
Its vectors $c(x)$ as sets & \id{TwoLinks} & \id{Second.vec_part}\\
Its further examples, Lemma~\ref{lem:keys} (a), (b) & \id{TwoChoice} & \id{Second.vectors}, \id{Second.length_le}\\
Its choice is certified, \eqref{eq:further} & \id{TwoChoice} & \id{Second.grp_stable}\\
Two tests for $x\in Y_j$ & \id{TwoChoice} & \id{Second.variable_iff}\\
Variable locations of the last group & \id{TwoLinks} & \id{Second.last_variable}\\
Its five comparisons, Lemma~\ref{lem:scores} & \id{TwoCells} & \id{Second.score_wins}\\
Its certificates, Lemma~\ref{lem:mix} & \id{TwoKey} & \id{Second.certs_hull}\\
At most $2^{25}$ subsets in a test & \id{TwoLast} & \id{Second.test_size}\\
\midrule
Acceptance test by a search & \id{SupportSearch} & \id{Explicit.accepts_search}\\
Acceptance test with integers & \id{AcceptProgram} & \id{Clock.acceptT_val}\\
Cost of an acceptance test & \id{AcceptCost} & \id{Clock.accept_cost}\\
Bounds on cost functions, every $d$ & \id{EncoderCost} & \id{Clock.time_bound}, \id{Clock.cost_bound}\\
Bounds on cost functions, $d=2$ & \id{TwoCost} & \id{Second.cost_bound_two}\\
Count with a variable for this cost & \id{CountTheorem} & \id{Explicit.operation_count}\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}

\end{document}